\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[protrusion=false]{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode,hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfglyphtounicode
  \newcommand{\maplargemath}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}%
    \pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}%
    \pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{ceilingleft#1}{2308}%
    \pdfglyphtounicode{ceilingright#1}{2309}%
    \pdfglyphtounicode{braceleft#1}{007B}%
    \pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}}
  \maplargemath{big}\maplargemath{Big}
  \maplargemath{bigg}\maplargemath{Bigg}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{logicalandtext}{22C0}
  \pdfglyphtounicode{logicalanddisplay}{22C0}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{tildewide}{0303}
  \pdfglyphtounicode{tfm:msbm10/R}{211D}
  \pdfglyphtounicode{tfm:msbm10/C}{2102}
  \pdfglyphtounicode{tfm:msbm10/Z}{2124}
\fi
\hypersetup{pdftitle={Sharp growth bounds and signed transfer at spectral crossings},
 pdfauthor={Haibo Lu},pdfsubject={Linear dynamics and entry--exit problems}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\sym}{Herm}
\newcommand{\wed}[1]{\bigwedge\nolimits^{#1}}
\newcommand{\step}[1]{\par\noindent\textbf{#1}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\definecolor{deepblue}{HTML}{076AB4}
\definecolor{burnt}{HTML}{B94410}
\definecolor{teal}{HTML}{008371}
\title{Sharp growth bounds and signed transfer\\ at spectral crossings}
\author{Haibo Lu\\ \normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Consider $\eps y'=A(x)y$ on a bounded interval in arbitrary fixed
dimension $n$. Let $U$ be the transfer matrix and $S_j$ the
integrated sum of the $j$ largest real parts in the spectrum of
$A(x)$. Assume $A$ is uniformly $C^s=C^{k,\beta}$, where
$s=k+\beta$, $k\in\{0,1\}$ and $0<\beta\le1$. Each disk of a fixed
radius contains at most $m$ eigenvalues counted with multiplicity,
for an integer $2\le m\le n$.
We prove $\eps\log\|\wed j U\|\le S_j+C\eps^{\min\{s/(m+s),1/m\}}$
for $1\le j\le n$. For each $1\le j<n$ this order is sharp
uniformly over the class, allowing $\eps$-dependent paths.
Crossings need not be isolated. A signed expansion gives
exponentially small relative error in the full output norm
for each nonzero input. Volume tests justify
recovery from terminal rows for separated groups. In coupled examples
every exterior norm attains its predicted leading growth, yet one
fixed input has superexponentially small output projections onto
several expanding groups along a sequence $\eps\to0$.
\end{abstract}

\section{Introduction}

Two Lipschitz matrix functions on $[-1,1]$,
\[
 A_1(x)=\diag(x,-x),\qquad A_2(x)=\diag(|x|,-|x|),
\]
have the same spectrum at every point. In the equation $\eps y'=A(x)y$
the transfer from $-1$ to $1$ is the identity for $A_1$ and has norm
$e^{1/\eps}$ for $A_2$. The integral of the largest real part is one
in both cases. It overestimates the scaled logarithm of the norm by
one in the first system. By how much can it \emph{underestimate} growth
when the eigenspaces move, meet or cease to span the space?

We give a sharp uniform answer for vectors and volumes. Consider the
transfer matrix
\begin{equation}\label{eq:system}
 \eps\partial_x U(x,t)=A(x)U(x,t),\qquad U(t,t)=I_n,
 \qquad a\le t\le x\le b,\qquad b-a\le L .
\end{equation}
The complex $n\times n$ matrix $A$ may depend on $0<\eps<1$ and need
not have a limit. Write $\alpha_1(B)\ge\cdots\ge\alpha_n(B)$ for the
ordered real parts of the eigenvalues of $B$, repeated according to
algebraic multiplicity. Put
\begin{equation}\label{eq:rates}
 \sigma_j(B)=\sum_{i=1}^j\alpha_i(B),\qquad
 S_j(x,t)=\int_t^x \sigma_j(A(u))\dd u,\qquad S=S_1 .
\end{equation}
With the Euclidean norm, $\|\wed j U\|$ is the largest factor by
which $U$ expands a $j$-dimensional volume. It equals the product
of the $j$ largest singular values, by singular value decomposition.

We use $C^s=C^{k,\beta}$ for $s=k+\beta$ with integer $k\ge0$ and
$0<\beta\le1$. Thus a $C^1$ bound in this scale means a Lipschitz
bound. For all $x\in[a,b]$ and $z\in\C$ assume
\begin{equation}\label{eq:class}
 \|A\|_{C^s}\le M,\qquad 0<s\le2,\qquad
 \#\{\lambda\in\spec A(x):|\lambda-z|\le\rho\}\le m,
\end{equation}
where $m$ is an integer with $1\le m\le n$, $\rho>0$ is fixed and the count includes multiplicity.
Taking $m=n$ leaves the spectrum unrestricted. A smaller $m$ limits
how many roots can come close at once. Their real parts may all agree.
Define
\begin{equation}\label{eq:d}
 d=\eps^{\theta_m(s)},\qquad
 \theta_m(s)=
 \begin{cases}
 \min\{s,1\},&m=1,\\
 \min\{s/(m+s),1/m\},&2\le m\le n.
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:main}
Under \eqref{eq:class}, for all sufficiently small $\eps$,
\begin{equation}\label{eq:upper}
 \eps\log\|\wed j U(x,t)\|\le S_j(x,t)+C d
 \qquad (1\le j\le n,\ a\le t\le x\le b).
\end{equation}
The constants depend only on $n,m,s,M,L,\rho$. For the evolution of
$A+E$, with $E$ integrable, the same estimate holds with the original
$S_j$ and the additional term $C d^{1-m}\int_t^x\|E(u)\|\dd u$.

For $j=n$ the unperturbed left side equals $S_n$. For every
$n\ge2$, $1\le m\le n$, $0<s\le2$ and $1\le j<n$, there are real
families satisfying \eqref{eq:class} with fixed bounds and an interval
$[t,x]$ such that
\begin{equation}\label{eq:lower}
 \eps\log\|\wed j U(x,t)\|-S_j(x,t)\ge c d
\end{equation}
for some $c>0$ and all small $\eps$. If $n=m\ge2$, a single family
works for every $j<n$ and its values have no common proper nonzero
complex invariant subspace. In this dimension a fixed polynomial
path suffices for $s\ge m/(m-1)$.
\end{theorem}

In particular, with no spectral restrictions the exponent uses
$m=n$ even when the exterior space has dimension $\binom nj$
much larger than $n$. For $m\ge2$ the sharp order at Lipschitz
regularity is $\eps^{1/(m+1)}$. The improvement with $s$ stops at $s=m/(m-1)$.
The two obstructions are a sequence of short pulses and the motion
of a single defective eigenspace. In dimension two the smooth
example reduces to Joye's moving nilpotent
\cite[preprint, Section~4, (4.2)--(4.4)]{Joye}. For each mechanism we
construct a solution whose first return to its entry radius
precedes the first subsequent zero of $S$ by order $d$.

For a fixed path that reaches multiplicity $m\ge2$ only on a
null set, Proposition~\ref{prop:null} improves the bound when
$s\ge m/(m-1)$. The positive part of
$\eps\log\|\wed j U(x,t)\|-S_j(x,t)$ is then $o(\eps^{1/m})$
uniformly over all subintervals.

A different estimate applies even to varying paths. A uniform
bound on the frozen exponentials after removal of their leading
exponential gives \eqref{eq:upper} with $d=\eps^{s/(1+s)}$
for $j=1$. Uniform diagonalizability gives this bound for every $j$
(Corollary~\ref{cor:better}). The proof uses polynomial
approximation and a choice of metrics of bounded variation
(Appendix~\ref{app:metric}).

We work with a norm on the original space in which the generator
acts, up to a small error, as a scalar on each of several mutually
orthogonal subspaces. Their dimensions give the multiplicities needed
in every $\sigma_j$. As roots move we can change the grouping at
bounded cost. In particular no Jordan chains or limiting spectral
decomposition need to be specified.

\subsection{From volumes to individual solutions}
The first example shows why even a sharp upper bound leaves a
question about transfer. In a system with several expanding groups,
the incident vector may have an exponentially small component in
one of them. For $\diag(1,-1)$ on an interval of length one,
input components of sizes $e^{-2/\eps}$ and $1$ give equal output
sizes. With coupling, the smaller input can itself be a signed or
complex sum. We keep the signs and phases
in an ordered expansion of the full matrix. On one partition,
$O(d/\eps)$ insertions suffice for error at most $e^{-Kd/\eps}$ after
normalization by $e^{-S_j/\eps}$ in each exterior degree.
With $O(1/(\eps\log(1/\eps)))$ insertions we obtain error at
most $e^{-K/\eps}$ relative to the norm of each full nonzero
image, for any prescribed $K>0$ (Corollary~\ref{cor:degree}).

We also ask what can be inferred from the transfer at one terminal
section $b$ when the groups have gaps in real part on $[c,b]$.
In addition to \eqref{eq:class}, suppose $A$ is continuously
differentiable there with uniformly bounded derivative and
uniformly positive gaps. Assume that for each cumulative
dimension $q$ of the groups in decreasing order of real parts,
\[
 \eps\log\|\wed q U(b,a)\|=S_q(b,a)+o(1).
\]
We prove that on any fixed $[p,b]$ with $c<p<b$ one can subtract
the projections of the slower terminal rows onto the faster ones,
then propagate each group separately. For general blocks we
must first solve a coupled problem with conditions at both $c$
and $b$ to find the evolution equations within the blocks.
In appropriate frames the resulting matrix $Y(x)$ satisfies
$\|U(x,a)Y(x)^{-1}-I\|=O(\eps)$. Thus the approximation works
even on the kernels of the fastest rows. Theorem~\ref{thm:recovery}
quantifies the volume loss allowed at each cut. If the system
is real, each group is a real line or a conjugate pair, and
the eigenvalues stay uniformly separated, two bounded continuous
derivatives suffice for propagation by quadrature. With earlier
hits excluded and a uniform outward radial rate, the error is
$O(\eps^2)$ in an interior return position and $O(\eps)$ in
direction and in physical time $T$ when $k=\eps T'>0$ is bounded.

\subsection{Relation to earlier estimates}
For a common frozen bound $\|e^{uB(t)}\|\le K e^{-\omega u}$
for $u\ge0$, $\omega\ge0$, and a Lipschitz constant $\ell$ in
time, Hill and Ilchmann \cite[Theorem~2.1(ii)]{Hill} bound the
increase in exponential rate by
$\sqrt{K\ell\log(\min\{2,K\})}$. In fast time $\ell=O(\eps)$
for a uniformly Lipschitz path. In dimension $m$, a margin $h$
above a common spectral ceiling allows $K=O(h^{1-m})$ by
triangularization. Balancing the two costs already gives
$h=\eps^{1/(m+1)}$. Subtracting the varying spectral abscissa
can destroy Lipschitz regularity. For instance the eigenvalues
of $\left(\begin{smallmatrix}0&1\\x&0\end{smallmatrix}\right)$
are $\pm\sqrt{x}$ for $x\ge0$.

For imaginary spectrum there is a related problem after Fourier
transformation of hyperbolic systems with time-dependent coefficients.
Under their hyperbolicity and regularity hypotheses, Kajitani and
Yuzawa \cite[Theorems~1.7--1.8]{Kajitani} give Gevrey well-posedness
for indices less than $1+\mu/\nu$, with time H\"older exponent
$\mu$ and multiplicity bound $\nu$. The reciprocal endpoint
$\nu/(\nu+\mu)$ is the power of $1/\eps$ in $d/\eps$ for
$s=\mu$, $m=\nu\ge2$. Colombini and M\'etivier \cite[abstract]{CM}
distinguish general systems from uniformly diagonalizable ones.
In particular, for uniformly diagonalizable two-dimensional
systems with $C^k$ coefficients in time they give the sharp
Gevrey threshold $1+k$. For their rotating nilpotent block of
size $m\ge2$ \cite[preprint, Section~2, (2.1)--(2.3)]{CM},
the logarithm of the amplification at Fourier frequency $\xi$
has order $|\xi|^{1-1/m}$ over a fixed positive time.

For a fixed matrix $N$ with $N^m=0$, $m\ge2$, Joye
\cite[Lemma~4.2]{Joye} gives $\eps\log\|U\|\le C\eps^{1/m}$
for the generator $P(t)^{-1}NP(t)+\eps B(t)$ on $[0,1]$,
where $P$ is continuously differentiable and invertible and
$B$ is continuous. H\"oller, Read and Harris
\cite[Section~I, (2)]{Holler} study a class of loops in the
similarity orbit of a single Jordan block of size $m$.
For selected initial states they obtain a term of order
$T^{1-1/m}$ in the logarithm of the multiplier after one circuit,
with $T=1/\eps$. They credit Joye for this power.
Theorem~\ref{thm:main} estimates growth along arbitrary paths
satisfying \eqref{eq:class} against the varying sums
\eqref{eq:rates}. The same root count in the original dimension
applies to every exterior degree. For $n=m\ge2$ the examples
in Theorem~\ref{thm:examples} attain the order of the excess at
all proper degrees simultaneously and give the first-return advance.

For two real rates meeting with a single eigenline, Kaklamanos,
Kuehn, Popovi\'c and Sensi
\cite[Assumption~1 and Theorem~1, (20)--(22)]{KKPS} propose
entry--exit balances in which the angular dynamics prescribe
a switch at the meeting or after a delay. Their six numbered
conditions allow the rates to meet at a common zero. In this
case the prescribed balance can miss the first return.
In the first example of \cite[Proposition~3.8, (3.23)--(3.25)
and Appendix~A]{Lu}, the linearized rates are $x$ and $2x$
and the system includes a localized cubic term. For entry
$y(-1)=\delta e_2$ with small fixed $\delta>0$, switching at
zero gives $1/\sqrt{2}$. The first return tends to $1$ and
both eigendirections contribute there. In the second example the slower direction
causes the return while the faster component is exponentially small.
Borsotti \cite[Remark~1 and Section~3]{Borsotti} treats multiple
scalar branches with fixed nilpotent parts and distinguishes
early returns from delayed exit.

In \cite[Theorem~2.5 and Corollary~3.7]{Lu}
we studied nonlinear passage with evolving slow variables in
arbitrary finite dimension. There the leading eigenvalues near
the ends are simple and real, and the bound in \cite[(2.5)]{Lu} excludes
return by the complementary modes alone. The argument uses
signed transfer and, near cancellation, a solution with mixed
boundary conditions. It allows an interior without gaps,
using a subexponential bound for the normalized evolution
\cite[(3.2)]{Lu}. A continuum of limiting exits for one input
already occurs in \cite[Corollary~7.5]{Lu}. Here we give a
uniform volume test for several outgoing groups of arbitrary
ranks, any of which may cause the first return. We also exhibit
simultaneous suppression in several groups for one fixed input
and quantify the delay windows, even when every exterior norm
attains its predicted leading growth.

In \cite[Construction~4.1, (4.1)--(4.2)]{Lu} we expanded the
entire normalized block propagator on every subinterval by
ordered integrals. In a uniformly bounded frame with bounded
inverse, the generator there has scalar plus skew-symmetric
blocks and $O(\eps)$ coupling. For the estimates in
\cite[Theorem~4.3, (4.6)]{Lu}, the scalar rates $\lambda_i$
have a common $C^{r+1}$ bound for a fixed integer $r\ge1$ and
satisfy $\max_{0\le k\le r}|(\lambda_i-\lambda_j)^{(k)}(x)|\ge c>0$
for every $x$ and $i\ne j$. This permits mergers of finite order.
For \eqref{eq:system} we interpolate from a piecewise constant
approximation to $A$ in the original coordinates. Theorem~\ref{thm:disk}
gives a bound on a complex disk in the interpolation parameter,
with one partition for all subintervals and exterior degrees.

For a graded system with distinguished extreme real slopes,
the proof of \cite[Theorem~6.5, Step~1]{Lu} rescales a central
group of dimension $n_c$ at spatial scale $\alpha$.
With $\eta=\eps/\alpha^2$, the cost of a new triangularization
at each cut leads to a margin of order
$(\eta\log(1/\eta))^{1/(n_c+1)}$ above the spectral abscissa.
Applied to the rescaled group alone with $m=n_c\ge2$,
Theorem~\ref{thm:main} gives a margin of order $\eta^{1/(n_c+1)}$
under a uniform Lipschitz bound. We compare successive norms at
bounded cost and return to Euclidean norms only at the two endpoints.

\par\noindent\textbf{Organization.}
Section~\ref{sec:expansion} reduces signed approximation to a
complex parameter estimate. In Section~\ref{sec:proof} we construct
norms from resolvent moments and control their changes as roots
regroup. Section~\ref{sec:sharp} proves sharpness and gives the
improvements for exceptional multiplicities and bounded frozen
exponentials, with the metric argument in Appendix~\ref{app:metric}.
Sections~\ref{sec:return} and~\ref{sec:recovery} use the bounds
to locate a first hit and justify the terminal row projections.
In Section~\ref{sec:mergers} we exhibit coalescing crossings at
which all the leading volumes are attained and one fixed input
can suppress arbitrarily many faster groups.

\par\noindent\textbf{Conventions and notation.}
We use complex Euclidean spaces, or their real forms for real data.
The norm on a matrix is the induced operator norm,
$B^*$ is the adjoint and $\sym B=(B+B^*)/2$.
For backward propagation we use $U(t,x)=U(x,t)^{-1}$.
We set $\log 0=-\infty$ and $r_+=\max\{r,0\}$. Constants denoted by $C$ and $c$ can
change from one occurrence to the next. All estimates are uniform
with the stated bounds and strict margins fixed.
We write $u\asymp v$ for nonnegative quantities when
$c v\le u\le C v$ with $c>0$.

\section{One expansion for the entire passage}\label{sec:expansion}

An expansion about a constant matrix is useful over a short
interval. Multiplying separately truncated matrices, however,
can obscure the size of the error after a cancellation. We use
one complex parameter on all intervals and estimate the analytic
family before extracting its coefficients.

\subsection{Truncation on a common partition}
The same background will be used for all subintervals $[t,x]$.
Either endpoint may fall inside a cell.

\begin{construction}\label{con:poly}
For a finite partition of $[a,b]$, let $B$ be constant on each
cell, equal to $A$ at the left endpoint, and put $F=A-B$.
Write $U^{(\zeta)}$ for the transfer of $B+\zeta F$, $\zeta\in\C$.
In particular $U^{(1)}=U$ and $U^{(0)}$ is a time-ordered product of
matrix exponentials. For $1\le j\le n$ and $N\ge0$ put
\begin{equation}\label{eq:taylor}
 T_{j,N}(x,t)=\sum_{k=0}^N[\zeta^k]\,\wed j U^{(\zeta)}(x,t),
\end{equation}
where $[\zeta^k]$ denotes the Taylor coefficient at zero.
\end{construction}

For fixed $j$ these coefficients are the iterated integrals
\begin{equation}\label{eq:iterate}
 W_0=\wed j U^{(0)},\qquad
 W_{k+1}(x,t)=\frac1\eps\int_t^x
 W_0(x,u) F(u)^{[j]} W_k(u,t)\dd u .
\end{equation}
Here $F^{[j]}$ sends $v_1\wedge\cdots\wedge v_j$ to the sum of
the $j$ wedges obtained by replacing one $v_i$ by $Fv_i$.
Indeed, differentiating a wedge of solutions gives this additive
compound in the generator. Variation of constants gives
\eqref{eq:iterate}, with
$\|\zeta^k W_k\|\le e^{CL/\eps}(C|\zeta|L/\eps)^k/k!$
by the volume of the ordered simplex. This proves convergence on
compact subsets of $\C$ for fixed $\eps$, as in the Peano--Baker
series \cite[Theorem~1]{Baake}. The degree in \eqref{eq:taylor}
counts all insertions along the passage. In general
$T_{j,N}\ne\wed j T_{1,N}$.

We use the frozen rates of $A$ itself throughout the disk of
complex interpolation. This is the estimate from which we deduce
both the upper bound in Theorem~\ref{thm:main} and the truncation
orders.

\begin{theorem}\label{thm:disk}
Under \eqref{eq:class} there are $C,c_0,\eps_0>0$ depending
only on $n,m,s,M,L,\rho$ with the following property.
For $0<\eps<\eps_0$ one partition with at most $C d/\eps$
cells for $m\ge2$ and at most $1+L/\eps$ cells for $m=1$
suffices for all $1\le j\le n$, $a\le t\le x\le b$,
$2\le R\le c_0/d$ and $|\zeta|\le R$. On this partition,
\begin{align}
 e^{-S_j(x,t)/\eps}\|\wed j U^{(\zeta)}(x,t)\|
   &\le C d^{-j(m-1)} e^{C R d/\eps},\label{eq:disk}\\
 e^{-S_j(x,t)/\eps}\|\wed j U(x,t)-T_{j,N}(x,t)\|
   &\le C d^{-j(m-1)}e^{C R d/\eps}
                       \frac{R^{-N}}{R-1} .\label{eq:tail}
\end{align}
\end{theorem}

The partition and the proof of \eqref{eq:disk} are given in
Section~\ref{sec:proof}. For \eqref{eq:tail}, apply Cauchy's
formula on $|\zeta|=R$ and sum $\sum_{k>N}R^{-k}$. A fixed
radius and the largest allowed radius give different uses of
the expansion.

\begin{corollary}\label{cor:degree}
For any $K>0$ the left side of \eqref{eq:tail} is at most
$e^{-Kd/\eps}$ for $N=\lceil C_K d/\eps\rceil$.
The error is at most $e^{-K/\eps}$ for the larger degree
\begin{equation}\label{eq:degree}
 N=\left\lceil\frac{C_K}{\eps\log(1/\eps)}\right\rceil .
\end{equation}
Increasing $C_K$ if necessary, we have simultaneously on all
the indicated intervals
\begin{equation}\label{eq:relative}
 \|T_{j,N}(x,t)v-(\wed j U(x,t))v\|
   \le e^{-K/\eps}\|(\wed j U(x,t))v\|
 \qquad(v\in\wed j\C^n).
\end{equation}
This includes multiple eigenvalues at either endpoint.
\end{corollary}
\begin{proof}
At $R=2$ the logarithm of $C d^{-j(m-1)}e^{2Cd/\eps}$ in
\eqref{eq:tail} is $O(d/\eps)$. Indeed, $\eps|\log d|=o(d)$
for $m\ge2$, while for $m=1$ the algebraic factor
$C d^{-j(m-1)}$ is constant. At $R=c_0/d$ use
$\log R\sim\theta_m(s)\log(1/\eps)$. Finally,
$|S_j|\le jML$ and backward integration gives
$\|(\wed j U)^{-1}\|\le e^{jML/\eps}$. Using $K+2nML$ in place
of $K$ for the normalized error in \eqref{eq:tail} at degree
\eqref{eq:degree} gives \eqref{eq:relative}.
\end{proof}

For \eqref{eq:relative} alone there is a shorter argument.
Put $\alpha=\min\{s,1\}$. For $m\ge2$ take a uniform mesh
of step $\eps/d$, shortening the last cell if necessary.
Since $\theta_m(s)\le\alpha/(1+\alpha)$, we have
$\|F\|_\infty=O((\eps/d)^\alpha)=O(d)$. For $m=1$ a step
of $\eps$ gives the same bound. Thus $B+\zeta F$ is bounded
on $|\zeta|\le R=c_0/d$. Gronwall's inequality and Cauchy's
formula bound the normalized tail by
$e^{C/\eps}R^{-N}/(R-1)$, sufficient at degree \eqref{eq:degree}
even after the inverse estimate. At $R=2$ the smaller degree
$O(d/\eps)$ relies on the sharper bound \eqref{eq:disk}.

A scalar path shows that the order in \eqref{eq:degree} is
necessary for the left endpoint samples of Construction~\ref{con:poly}
under the following mesh restriction. The degree counts insertions
and gives no bound on the work or precision needed to evaluate
and sum the integrals.

\begin{proposition}\label{prop:degree}
For $A=xI_m$ on $[0,1]$, $m\ge2$, on any partition with
$O(d/\eps)$ cells and maximum length tending to zero, a normalized
error in \eqref{eq:tail} at $(1,0)$ for $j=1$ of at most
$e^{-K/\eps}$, $K>0$, requires $N\ge c_K/(\eps\log(1/\eps))$.
\end{proposition}
\begin{proof}
For cell lengths $h_i$ let $p=\sum_i h_i^2/(2\eps)$.
Then $\int_0^1 F(x)\dd x=\eps p I_m$ and the normalized error
is exactly $e^{-p}\sum_{k>N} p^k/k!$. Cauchy--Schwarz gives
$p\ge c/d$, whereas $\eps p\le\max_i h_i/2=o(1)$.
The first omitted term is at least $e^{-p}/(N+1)!$ for small
$\eps$. Thus $p+(N+1)\log(N+1)\ge K/\eps$, as required.
\end{proof}

\subsection{What a signed approximation determines}
For a unit vector $v$, let $z=e^{-S(x,t)/\eps}U(x,t)v$ and define
the loss relative to frozen growth by
\begin{equation}\label{eq:loss}
 \mathcal L(x,t;v)=-\eps\log\|z\|,\qquad
 \eps\log\|U(x,t)v\|=S(x,t)-\mathcal L(x,t;v).
\end{equation}
By \eqref{eq:upper}, $\mathcal L\ge-Cd$. The loss can be of order
one even when the matrix norm attains $e^{S/\eps}$. For a linear
observation $D$, an error $\|\widehat z-z\|\le h$ gives
\[
 \big(\|D\widehat z\|-\|D\|h\big)_+
 \le\|Dz\|\le\|D\widehat z\|+\|D\|h .
\]
If $\|D\widehat z\|>2\|D\|h$, the error in $\eps\log\|Dz\|$
is at most $2\eps\|D\|h/\|D\widehat z\|$. An enclosure
$[0,h_1]$ with $h_1>0$ decides neither vanishing nor nonvanishing.
For an approximate input $\widehat v$ used with $T_{1,N}$, add
$e^{-S/\eps}\|T_{1,N}\|\|\widehat v-v\|$ to the absolute error.
With exact input, \eqref{eq:relative} gives error at most
$2e^{-K/\eps}$ in the unit direction of the full image.

Under $y=P(x)u$, with $P$ invertible and absolutely continuous,
\begin{equation}\label{eq:frame}
 \widetilde A=P^{-1}AP-\eps P^{-1}P',\qquad
 U(x,t)=P(x)\widetilde U(x,t)P(t)^{-1}.
\end{equation}
Thus an error in $\widetilde U$ costs at most
$\|P(x)\|\|P(t)^{-1}\|$ times its norm. The incoming vector in
the new frame is $P(t)^{-1}v$, and the outgoing norm is
$\|P(x)u\|$. For $h>0$, omitting the incoming factor with
$P=\diag(\eps^h,1)$ and $v=e_1$ changes the scaled logarithm by
$h\eps\log(1/\eps)$ in magnitude. With $P=\diag(e^{-h/\eps},1)$
the change is $h$.

The frozen sums depend on the generator used. If $P,P^{-1},P'$
are bounded, the eigenvalues in the two frames can be paired
within $C\eps^{1/m}$ by Lemma~\ref{lem:roots} applied to
$P^{-1}AP$. Rapid rotation can change the leading integral.
For $A=\diag(1,-1)$ and a rotation $P$ at speed $2/\eps$,
$\widetilde A$ is similar pointwise to
$A-2\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
whose eigenvalues are purely imaginary.

\section{Proof of the growth bound}\label{sec:proof}

We prove Theorem~\ref{thm:disk} and the upper estimates in
Theorem~\ref{thm:main}. For $m\ge2$ we work at spectral resolution
$\eta=Rd$. A norm adapted to a single frozen matrix may cost
$O(\eta^{1-m})$ in Euclidean coordinates. Paying this factor at
every cut would introduce a logarithm in the error. We shall pay
it only at the initial endpoint. Three properties suffice.

First, in the adapted norm the generator is within $O(\eta)$ of
a normal operator with the correct spectral counts. This controls
all the volumes in the original dimension. Second, the norms
on either side of each cut are comparable by a constant independent
of $\eta$, even if different roots are grouped together. Third,
within a cell the integrated relative variation of the norm is
bounded. For $s\le1$ we keep the norm fixed on cells of length
proportional to $\eps/d$. For $s>1$ we move it, using a scalar
variation estimate for one coefficient of each local characteristic
polynomial. The resulting number of cells is
$O(d^{1-m}+d^{-m/s})$. Both terms are at most $d/\eps$
if and only if $\eps\le d^m$ and $\eps\le d^{1+m/s}$.
The smallest such $d$ is exactly \eqref{eq:d}.

\subsection{Resolvent moments and volume growth}
We first estimate the motion of a multiset of roots. The following
argument also applies when $m=1$.

\begin{lemma}\label{lem:roots}
Let $\|B\|\le M$ and assume the disk condition in \eqref{eq:class}
for $B$. Write $R_B(z)=(zI-B)^{-1}$. For sufficiently small $h>0$,
\[
 \dist(z,\spec B)\ge h\quad\Longrightarrow\quad
 \|R_B(z)\|\le C h^{-m}.
\]
If $\|Y-B\|\le c h^m$ with $c$ sufficiently small, the roots of
$B$ and $Y$ can be paired within $h$.
\end{lemma}
\begin{proof}
For $|z|\le 2M+2$ the adjugate is bounded and at most $m$ factors
of $\det(zI-B)$ can have modulus less than $\rho$. For larger
$|z|$ use the Neumann series. Surround the roots of $B$ by the
union of disks of a common radius between $h/(4n)$ and $h/(3n)$,
avoiding tangencies and multiple intersections of distinct circles.
The resolvent bound excludes roots of $B+t(Y-B)$ on the boundary
for $0\le t\le1$. Each component retains its count and has
diameter at most $2n\cdot h/(3n)<h$, so the roots can be paired
within components.
\end{proof}

Fix $0<\eta\le\eta_0$ with $16n\eta_0<\min\{1,\rho\}$.
Now take disks about the roots of $B$ of a common radius between
$\eta$ and $2\eta$, with the same convention for intersections.
For each component choose one root $z_i$ of $B$ in it and write
$\Gamma_i$ for the oriented boundary, including any inner
boundaries. Diameters and boundary lengths are at most $C\eta$.
Let $\|Y\|\le M+1$ and suppose the roots of $Y$ are paired with
those of $B$ within $\eta/4$. For each $v$ we form a Euclidean
direct sum of moments and use its norm. Explicitly,
\begin{equation}\label{eq:moments}
 \begin{aligned}
 J_Y v&=(J_{i,l}v)_{i,\,0\le l<n},\\
 J_{i,l}v&=\frac{1}{2\pi\ii}\int_{\Gamma_i}
 \left(\frac{z-z_i}{\eta}\right)^l R_Y(z)v\dd z
 =\left(\frac{Y-z_i I}{\eta}\right)^l P_i(Y)v .
 \end{aligned}
\end{equation}
Here $P_i(Y)=J_{i,0}$ is the spectral projection onto the sum of
the generalized eigenspaces inside $\Gamma_i$. Both identities
follow by integrating the finite Laurent series of the resolvent
on each Jordan block. The contours and centres are suppressed in
the notation $J_Y$.

\begin{lemma}\label{lem:moments}
The map \eqref{eq:moments} satisfies
\begin{equation}\label{eq:equiv}
 C^{-1}\|v\|\le\|J_Yv\|\le C\eta^{1-m}\|v\|.
\end{equation}
On $\ran J_Y$, $J_Y Y J_Y^{-1}=Z+O(\eta)$, where $Z$ acts as
$z_i I$ on mutually orthogonal summands of dimensions
$\operatorname{rank}P_i(Y)$. For each fixed $c>0$,
\begin{equation}\label{eq:point}
 \dist(z,\spec Y)\ge c\eta\quad\Longrightarrow\quad
 \|R_Y(z)v\|\le C_c\eta^{-1}\|J_Yv\|.
\end{equation}
Any two admissible choices at the same $Y,\eta$ give uniformly
equivalent norms.
\end{lemma}
\begin{proof}
The zeroth moments sum to $v$. On the contours the factors in
$\det(zI-Y)$ have modulus at least $3\eta/4$, and all but at most
$m$ have modulus at least $\rho/2$ by pairing. The adjugate bound
and integration over length $O(\eta)$ prove \eqref{eq:equiv}.

The images of the spectral subspaces occupy disjoint summands
in the target. On summand $i$ the action of $(Y-z_i I)/\eta$
shifts the moments by one. Its eigenvalues on $\ran P_i(Y)$
are bounded. Cayley--Hamilton on this subspace therefore expresses
the moment of degree $n$ in terms of preceding moments with bounded
coefficients. Hence the transported operator there is
$z_i I+\eta E_i$ with $\|E_i\|\le C$. For
$\lambda=(z-z_i)/\eta$, the inverse of $\lambda I-E_i$ is bounded
when $\dist(\lambda,\spec E_i)\ge c$, by the adjugate for
$|\lambda|\le 2C+1$ and a Neumann series otherwise. Applying
$J_Y^{-1}$ on its range gives \eqref{eq:point}.
Inserting \eqref{eq:point} for one choice into the contour integrals
of the other proves the comparison, even for different groupings.
\end{proof}

Here is the volume estimate we will use on each cell. Suppose
$J=J(x)$ satisfies \eqref{eq:equiv}, is absolutely continuous and
$\|J'v\|\le w(x)\|Jv\|$. Suppose, on its range,
\[
 \|J(B+\zeta F)J^{-1}-Z\|\le C\eta
\]
for a normal $Z$ whose eigenvalues pair within $C\eta$ with those
of $A(x)$. For $j$ independent solutions of the interpolated
equation, let $X$ have their images under $J$ as columns. Then
\begin{equation}\label{eq:volume}
 \frac12\frac{\dd}{\dd x}\log\det(X^*X)
 =\Re\tr((X^*X)^{-1}X^*X')
 \le\frac{\sigma_j(A(x))+C\eta}{\eps}+j w(x).
\end{equation}
Indeed $X(X^*X)^{-1/2}$ has orthonormal columns. In an eigenbasis
of $Z$, the real trace of its compression to these columns is
a weighted sum of the real parts, with weights in $[0,1]$ summing
to $j$. The norm bound on $J'J^{-1}$ suffices even if the range
of $J$ moves. By \eqref{eq:equiv}, adding $E$ to the generator
costs at most $C\eta^{1-m}\|E\|/\eps$ on the right of
\eqref{eq:volume}.

\subsection{Fixed norms for H\"older paths and simple spectra}
Assume first $m\ge2$ and $0<s\le1$. Use cells of length
$\lambda d^{m/s}=\lambda\eps/d$, shortening the last one as
needed, with $\lambda>0$ sufficiently small. On each cell,
$\|F\|\le M\lambda^s d^m$. Use $\eta=Rd\le\eta_0$ and the
fixed map $J_B$. Lemma~\ref{lem:roots} pairs the roots of $A(x)$
with those of $B$ within $\eta/4$. Also
\[
 \|J_B\zeta Fv\|\le C R d^m\eta^{1-m}\|J_B v\|
             \le C\eta\|J_B v\|.
\]
Lemma~\ref{lem:moments} thus gives \eqref{eq:volume} with $w=0$.
At the next cut $B_1$ differs from $B$ by at most $M\lambda^s d^m$.
On the new contours $\dist(z,\spec B)\ge\eta/2$ and
\[
 R_{B_1}(z)v=(I-R_B(z)(B_1-B))^{-1}R_B(z)v .
\]
By Lemma~\ref{lem:roots} the inverse factor has norm at most two.
Integrating \eqref{eq:point} there gives
$\|J_{B_1}v\|\le C\|J_Bv\|$.

For $m=1$ and any $s$ in \eqref{eq:class}, take cells of length
$\eps$ up to a shorter last one. Use the norm
$(\sum_i\|P_i(B)v\|^2)^{1/2}$ with the individual spectral
projections. It is uniformly equivalent to the Euclidean norm,
and $B$ is normal in it. Here $\|F\|\le Cd$.
The projections at the next cut differ by $O(d)$ after pairing,
by the resolvent identity on circles of radius $\rho/2$.
Thus the norm changes by a factor at most $1+Cd$. We have
\eqref{eq:volume} with $\eta=Rd$ and $w=0$ by
Lemma~\ref{lem:roots}, and the product of all change factors
is bounded by $\exp(Cd/\eps)$.
\subsection{Fewer cuts for differentiable paths}
For $1<s\le2$ and $m\ge2$, freezing according to the change of
$A$ alone at scale $d^m$ can require too many cuts. We will instead
allow changes of size $d^{m-1}$ and separately control the constant
term of each centred characteristic polynomial. The following
integral estimate includes the critical case $s=k/(k-1)$.

\begin{lemma}\label{lem:variation}
If the complex function $f$ has bounded $C^{1,s-1}$ norm on an
interval of length at most $L$, then for $k\ge2$ and $0<d\le1$,
\begin{equation}\label{eq:variation}
 \int\frac{|f'(x)|}{d+|f(x)|^{1/k}}\dd x
 \le C(1+d^{k-1-k/s}).
\end{equation}
\end{lemma}

For real $f$ the root estimate of Ghisi and Gobbino
\cite[Theorem~2.2]{GG} gives a uniform weak $L^{s/(s-1)}$
bound for the derivative of $|f|^{1/s}$, hence an $L^1$ bound.
This also yields \eqref{eq:variation}, since for bounded $u\ge0$
we have $u^{1-1/s}/(d+u^{1/k})\le C(1+d^{k-1-k/s})$.
We give a direct proof.

\begin{proof}
It suffices to sum the estimates for the real and imaginary parts.
For real $f$, on a component of $\{f'\ne0\}$ of length $l$ with
a stationary endpoint, the oscillation is at most $C l^s$. Changing
variables to $f$ bounds the integral on that component by
\[
 C\min\{l^s/d,\ l^{s(1-1/k)}\}.
\]
For the latter bound integrate $|u|^{-1/k}$ over the range of $f$.
Divide by $l$. The first bound for $l\le d^{k/s}$ and the second
for $l>d^{k/s}$ give a quotient bounded by the right side of
\eqref{eq:variation}. The lengths sum to at most $L$. A component
with no stationary endpoint occupies the whole interval and the
change of variables gives a constant bound.
\end{proof}

We first divide $[a,b]$ into a bounded number of intervals on
which fixed contours separate groups of at most $m$ roots.
At the left endpoint join roots at distance at most $\rho/(10n)$
and take the connected groups. They have diameter at most
$\rho/10$ and mutual distance at least $\rho/(10n)$.
The boundaries of unions of disks of a smaller fixed radius
separate the groups. The resolvent bound gives a uniform matrix
neighbourhood in which the same contours work. By the derivative
bound on $A$ we may take the intervals short enough to stay in
half of each neighbourhood.

For group $g$ let $p_{g,Y}$ be the corresponding monic factor
of $\det(zI-Y)$, of degree $k=k_g$, with mean root $\mu_g(Y)$.
The coefficients and mean are analytic in $Y$, with bounded first
two derivatives in a fixed smaller neighbourhood. Indeed the
integrals of $z^l\tr R_Y(z)/(2\pi\ii)$ give the power sums, and
Newton's identities give the coefficients. For $k\ge2$ write
\begin{equation}\label{eq:centred}
 p_{g,Y}(z)=(z-\mu_g)^k+
 \sum_{l=1}^{k-2} a_{g,l}(Y)(z-\mu_g)^l+w_g(Y).
\end{equation}
In particular $w_g(A(x))$ has bounded $C^{1,s-1}$ norm.

On each such interval place a cut whenever the integral of
\begin{equation}\label{eq:mesh}
 d^{1-m}\|A'\|+
 \sum_{g:k_g\ge2} d^{1-k_g}
 \frac{|(w_g(A))'|}{d+|w_g(A)|^{1/k_g}}
\end{equation}
reaches a small constant $\lambda>0$, restarting at each cut.
By \eqref{eq:variation} the total integral is at most
$C(d^{1-m}+d^{-m/s})\le C d/\eps$. This partition is independent
of $R$, $\zeta$ and $j$. For the scalar path of
Proposition~\ref{prop:degree} the first term of \eqref{eq:mesh}
alone ensures that the maximum cell length tends to zero.

\subsection{The moving norm on a cell}
The groups in \eqref{eq:centred} control the mesh and the
variation of the determinant. For the norm we use the finer contours of
\eqref{eq:moments} at $\eta=Rd$, centred at roots of the left
endpoint matrix $B$. On this cell put
\[
 Y=B+\zeta(A-B),\qquad
 D_g=\max_{p_{g,B}(\lambda')=0}|\lambda'-\mu_g(B)|.
\]
The constant term in \eqref{eq:centred} must be controlled more
accurately when $D_g$ is small.

\begin{lemma}\label{lem:cell}
Let $|\zeta|\le R$ and $2\le R\le c_0/d$ as in
Theorem~\ref{thm:disk}. For $c_0$ and $\lambda$ sufficiently
small, $Y$ stays in the
neighbourhood of analyticity and its roots pair with those of
$B$ within $\eta/4$. Set
\begin{equation}\label{eq:W}
 W=\eta^{1-m}\|Y'\|+
 \sum_{g:k_g\ge2}\eta^{1-k_g}
       \frac{|(w_g(Y))'|}{D_g+\eta}.
\end{equation}
Then $\int_{\rm cell}W\dd x\le C\lambda$ and
$\|J'_Yv\|\le CW\|J_Yv\|$ on the fixed contours of this cell.
\end{lemma}

\begin{proof}
We estimate the coefficients after interpolation, then the
determinant away from the roots of $B$, and finally the derivative
of each moment. All integrals in this proof are on the cell.

\step{Step 1. Variation of the coefficients.}
Put $H=\int\|A'\|$ and $H_g=\int|(w_g(A))'|$ for $k=k_g\ge2$.
As $|w_g(B)|\le D_g^k$, the choice \eqref{eq:mesh} gives
\[
 H\le\lambda d^{m-1},\qquad
 H_g\le\lambda d^{k-1}(d+D_g+H_g^{1/k}).
\]
If $H_g^{1/k}>d+D_g$, we obtain
$H_g^{(k-1)/k}\le2\lambda d^{k-1}$, impossible for
$2\lambda<1$. Hence $H_g\le2\lambda d^{k-1}(D_g+d)$.
Moreover $\sup\|Y-B\|\le RH\le\lambda\eta^{m-1}$, so the
neighbourhood can be used. Subtracting $\zeta D w_g(A)A'$
from $D w_g(Y)\zeta A'$ and using bounded second derivatives,
we find
\[
 \int|(w_g(Y))'|\le R H_g+C R^2 H^2
             \le C\lambda\eta^{k-1}(D_g+\eta).
\]
Here $2m-2\ge k$ and $\eta\le1$. This and $\int\|Y'\|\le RH$
give the claimed bound on $\int W$.

\step{Step 2. Relative change of the determinant.}
Fix $|z|\le 2M+2$ with $\dist(z,\spec B)\ge\eta/(32n)$.
In a group of size $k\ge2$, put $r=|z-\mu_g(B)|$.
Each of the $k$ distance factors in $|p_{g,B}(z)|$ is at
least $\eta/(32n)$. Keep the largest factor separately.
By averaging it is at least $r$, and by the triangle inequality
it is at least $D_g/2$. Consequently
\begin{align*}
 |p_{g,B}(z)|&\ge c\eta^{k-1}(r+D_g+\eta),\\
 |\partial_x p_{g,Y}(z)|&\le |(w_g(Y))'|+
                          C\|Y'\|(r+D_g+\eta).
\end{align*}
For the derivative bound use $|z-\mu_g(Y)|\le r+C\eta$ in
\eqref{eq:centred}. When the mean in the linear term is
differentiated, there is no remaining power of $z-\mu_g(Y)$.
For $k\ge3$ this term is controlled by
$|a_{g,1}(B)|\le kD_g^{k-1}$ and
$|a_{g,1}(Y)-a_{g,1}(B)|\le C\eta$. For $k=2$ it is absent.

Thus $|\partial_x p_{g,Y}|/|p_{g,B}|\le CW$. A singleton costs
at most $C\eta^{-1}\|Y'\|\le CW$. Integrating gives
$p_{g,Y}/p_{g,B}=1+O(\lambda)$ for every group. For
$p_Y(z)=\det(zI-Y)$, multiplication and differentiation yield
\begin{equation}\label{eq:det}
 |p_Y|\ge |p_B|/2,\qquad |\partial_x p_Y|\le CW|p_B|
\end{equation}
after decreasing $\lambda$. The roots therefore stay inside
the union of disks about $\spec B$ of a common radius between
$\eta/(32n)$ and $\eta/(16n)$, with the count on each component
unchanged. The diameter bound gives the pairing.

\step{Step 3. Derivative of the moments.}
On the contours of \eqref{eq:moments},
\[
 \partial_x R_Y(z)=
 \frac{\partial_x\adj(zI-Y)}{p_Y(z)}
 -\frac{\partial_x p_Y(z)}{p_Y(z)}R_Y(z).
\]
By \eqref{eq:det}, the first term is bounded by
$C\eta^{-m}\|Y'\|$. By \eqref{eq:point} and \eqref{eq:det}, the
second applied to $v$ has norm at most
$CW\eta^{-1}\|J_Yv\|$. Integration over length $O(\eta)$
and \eqref{eq:equiv} prove the derivative bound.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:disk} and the upper bound in
Theorem~\ref{thm:main}]
For $s>1$ and $m\ge2$ use $J_Y$ and $w=CW$ in \eqref{eq:volume}.
Lemma~\ref{lem:cell} applied at $\zeta=1$ pairs the eigenvalues
of $A(x)$ with the reference roots of $B$. Hence the normal
part has the required real parts up to $O(\eta)$, also when
$\zeta$ is complex.

At a cut the interpolated matrix can jump. Let $A_1$ be the
physical matrix at the right end of the cell. On each fixed
vector, the norms for $B+\zeta(A_1-B)$ and $A_1$ in the old
contours are comparable to the norm for $B$, by integrating
the derivative bound of Lemma~\ref{lem:cell} at $\zeta$ and
at $1$. We can now change contours at $A_1$ by
Lemma~\ref{lem:moments}, as in Figure~\ref{fig:cut}.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
    comp/.style={very thick,<->,>=Latex,deepblue},
    regroup/.style={very thick,<->,>=Latex,burnt,dashed}]
\node at (1.45,1.55) {left endpoint};
\node at (7.15,1.55) {end of old cell};
\node at (12.55,1.55) {start of new cell};
\node (B) at (1.45,0) {$\|J^{\rm old}_{B}v\|$};
\node (Z) at (7.15,.72) {$\|J^{\rm old}_{B+\zeta(A_1-B)}v\|$};
\node (A) at (7.15,-.65) {$\|J^{\rm old}_{A_1}v\|$};
\node (N) at (12.55,-.65) {$\|J^{\rm new}_{A_1}v\|$};
\draw[comp] ($(B.east)+(0,.09)$) -- node[above,sloped,text=black] {$\zeta$} (Z.west);
\draw[comp] ($(B.east)-(0,.09)$) -- node[below,sloped,text=black] {$1$} (A.west);
\draw[regroup] (A.east) -- node[above,text=black] {same matrix} (N.west);
\node[align=center] at (1.55,-1.93) {Contours in the special\\case $B=A_1$};
\begin{scope}[shift={(7.15,-1.93)}]
 \foreach \x in {-.51,.51}{
  \draw[deepblue,thick] (\x,0) circle[radius=.39];
  \fill (\x,0) circle[radius=1.7pt];
 }
\end{scope}
\begin{scope}[shift={(12.55,-1.93)}]
 \pgfmathsetmacro{\anglecut}{acos(.51/.62)}
 \draw[burnt,thick,dashed] (-.51,0) ++(\anglecut:.62)
  arc[start angle=\anglecut,end angle=360-\anglecut,radius=.62]
  arc[start angle=180+\anglecut,end angle=540-\anglecut,radius=.62];
 \foreach \x in {-.51,.51}{\fill (\x,0) circle[radius=1.7pt];}
\end{scope}
\end{tikzpicture}
\caption{Variation (solid) and regrouping (dashed) at a cut.}
\label{fig:cut}
\end{figure}

The comparison factors for $j$-volumes are at most the $j$th
powers of those for vectors. For $m\ge2$ the number of cuts and
the integral of $w$ are both $O(d/\eps)$. For $m=1$ the
product of norm changes is bounded by $\exp(Cd/\eps)$ by
Section~\ref{sec:proof}.2. Passing to Euclidean norms at the
two outer ends costs at most $C\eta^{-j(m-1)}$ in total, even
on partial cells. Integrating \eqref{eq:volume} and maximizing
over initial orthonormal $j$-tuples gives \eqref{eq:disk}, hence
\eqref{eq:tail}. With $R=2$ and $\zeta=1$ the same proof,
including the contribution of $E$ in \eqref{eq:volume}, gives
\eqref{eq:upper} and its perturbation estimate. For $j=n$ and
$E=0$ equality with $S_n$ follows by differentiating $\det U$.
\end{proof}

For $m\ge2$ the fixed-norm proof also works for a general common
modulus of continuity $\omega$. It suffices for \eqref{eq:disk}
and \eqref{eq:tail} that $d\to0$, $d\ge\eps$ and
$\omega(\eps/d)\le c d^m$ for a small fixed $c$.
For instance one can take
$d=\max\{\sqrt\eps,(\omega(\sqrt\eps)/c)^{1/m}\}$.
If $d\ge\eps\log(1/\eps)$ the prefactor is absorbed in
\eqref{eq:upper} as well.

\section{Sharpness and the role of frozen transients}\label{sec:sharp}

The growth left over after subtracting $S_j$ can come from
oscillations on a short scale or from the motion of a defective
eigenspace along a fixed smooth path. We establish the lower
bounds in Theorem~\ref{thm:main} and identify two conditions
under which the upper bounds improve.

\subsection{Two mechanisms for the lower bound}
For a unit incident vector, its first return to the unit sphere
can occur before the first subsequent zero of $S$. We construct
the lower examples so that the difference between the two
positions also has the sharp order $d$.

\begin{theorem}\label{thm:examples}
For $n=m\ge2$ and every $0<s\le2$ there is a real family
satisfying \eqref{eq:class} on $[-1,3/2]$, with no common
proper nonzero invariant subspace over $\C$ for each small
$\eps$, such that \eqref{eq:lower} holds on $[-1,1]$
simultaneously for $1\le j<m$. There are constants
$K>0$ and $\gamma>\bar a\ge0$ such that, uniformly in $x$,
\begin{align}
 \eps\log\|U(x,-1)e_1\|
   &=K(x^2-1)/2+\gamma d(x+1)+O(\eps),\label{eq:actual}\\
 S(x,-1)&=K(x^2-1)/2+\bar a d(x+1)+O(\eps).\label{eq:frozen}
\end{align}
The first zeros $x_e,x_\alpha$ after $-1$ of the respective
left sides satisfy
\begin{equation}\label{eq:advance}
 x_e=1-2\gamma d/K+O(\eps),\qquad
 x_\alpha-x_e=2(\gamma-\bar a)d/K+O(\eps).
\end{equation}
For $s\ge m/(m-1)$ the family can be a fixed polynomial.
\end{theorem}

\begin{proof}
Write $A=KxI+A_0$ and remove the scalar exponential throughout
the constructions. The scalar term adds $jK(x^2-1)/2$ to
both $\eps\log\|\wed j U(x,-1)\|$ and $S_j(x,-1)$. Let $J$ have ones on the superdiagonal
and zeros elsewhere, $E=e_m e_1^T$ and
$\Delta=\diag(1,d,\ldots,d^{m-1})$. We give the two constructions
and then compare their exterior powers.

\step{Case 1. $s<m/(m-1)$.}
Put $h=\eps/d$ and
\[
 A_0(x)=J+d^m u((x+1)/h)E .
\]
Here $u$ is a smooth nonnegative one-periodic function, supported
in a short interval inside each period and of integral one per
period. Since $d^m=h^s$, the $C^s$ bounds follow by scaling,
including the seminorm of the first derivative for $s>1$.
An invariant subspace common to these matrices is invariant
under $J$ and $E$. If nonzero, it contains $e_1$ by application
of powers of $J$, then $Ee_1=e_m$ and hence all coordinate vectors.

The substitution $y=\Delta v$, $t=(x+1)/h$ after scalar removal
gives $v'=(J+u(t)E)v$. Its period matrix $P$ satisfies entrywise
\[
 P\ge e^J+\int_0^1 e^{(1-t)J}u(t)E e^{tJ}\dd t
\]
by nonnegativity of the remaining ordered integrals. Each entry
of the integral is positive, and its trace is
$e_1^T e^J e_m=1/(m-1)!$. Hence the spectral radius $e^\gamma$
is at least $\tr P/m\ge 1+1/m!$. There is a positive eigenvector
for this radius. Indeed $v\mapsto Pv/\|Pv\|_1$ has a fixed point
on the probability simplex by Brouwer's theorem. It is positive,
and the maximum norm weighted by its coordinates bounds the
spectral radius by its eigenvalue.

After the first period $Pe_1$ lies between two positive multiples
of this eigenvector. After $k\ge1$ periods each component is
therefore comparable to $e^{k\gamma}$. Evolution over a fraction
of a period is bounded and preserves the lower bound on the first
component, also in the first period. Since $\Delta$ leaves that
component unchanged, this proves \eqref{eq:actual}. The characteristic
polynomial of $A_0$ is $z^m-d^m u(t)$. Thus
$\alpha_1(A_0)=d u(t)^{1/m}$, and an incomplete period costs
$O(dh)=O(\eps)$ in \eqref{eq:frozen}. By H\"older's inequality
$\int_0^1 u^{1/m}\le|\operatorname{supp}u\cap[0,1]|^{1-1/m}$.
Choose the support so short that
\begin{equation}\label{eq:pulse}
 \bar a=\int_0^1u(t)^{1/m}\dd t,\qquad
 (m-1)^2\bar a<\log(1+1/m!).
\end{equation}

\step{Case 2. $s\ge m/(m-1)$.}
Take $P(x)=I-(x+1)E$ and $A_0=PJP^{-1}$. Since $E^2=0$,
$A_0$ is polynomial. At $-1$ the invariant subspaces of $J$
are precisely the initial coordinate spans, as seen by applying
successive powers to a vector of largest possible last nonzero
index. For $x>-1$ the map $P(x)$ changes each proper nonzero
such span. Thus the family is irreducible and $\bar a=0$.

In the frame $P(x)$, \eqref{eq:frame} gives $J+\eps E$.
Conjugating by $\Delta$ gives $d(J+E)$, where $d=\eps^{1/m}$.
The matrix $J+E$ is a cyclic permutation. The first component of
$e^{t(J+E)}e_1$ is positive by the series and asymptotic to
$e^t/m$ by the roots of unity decomposition, so it is comparable
to $e^t$ for all $t\ge0$. The full norm is at most $e^t$.
Both $P(x)$ and $\Delta$ preserve the first component, so taking
$t=d(x+1)/\eps$ proves \eqref{eq:actual} with $\gamma=1$.

\step{Exterior powers and first zeros.}
In Case 1 let $\gamma_1\ge\cdots\ge\gamma_m$ be the logarithms
of the eigenvalue moduli of the period matrix. In Case 2 take
the ordered real parts of the eigenvalues of $J+E$.
In both cases $\gamma_1=\gamma$ and $\sum_i\gamma_i=0$ by
the zero trace of the generator. Thus for $j<m$
\[
 \sum_{i=1}^j\gamma_i\ge\frac{m-j}{m-1}\gamma,
\]
by averaging the last $m-1$ numbers. In Case 1, over $k$ full
periods the exterior norm is at least $\exp(k\sum_{i\le j}\gamma_i)$
by triangularization and the spectral radius bound. A partial
period has bounded inverse. In Case 2 the corresponding bound
uses time $2d/\eps$ on $[-1,1]$. The changes of basis and their
inverses cost $O(\eps|\log d|)=o(d)$ in the scaled logarithm.
Since $S_j(1,-1)\le 2jd\bar a+O(\eps)$ by \eqref{eq:frozen},
we have
\[
 \eps\log\|\wed j U(1,-1)\|-S_j(1,-1)
 \ge 2d\left(\frac{m-j}{m-1}\gamma-j\bar a\right)-o(d).
\]
The parenthesis is positive for every $j<m$ by \eqref{eq:pulse}
in Case 1 and by $\bar a=0$ in Case 2.

Choose $K>4(1+\sup\|A_0\|)$. Both quantities in
\eqref{eq:actual}--\eqref{eq:frozen} decrease strictly on
$[-1,-1/2]$ and increase strictly on $[1/2,3/2]$, by the signs
of $\sym A$ there. On the intervening interval both are negative
for small $\eps$. They are positive at $3/2$. At each zero
divide by $x+1\ge3/2$ in \eqref{eq:actual} or \eqref{eq:frozen}
to obtain \eqref{eq:advance}.
\end{proof}

For $m=2$ the polynomial path in Case~2 of the proof of
Theorem~\ref{thm:examples} gives precisely Joye's example
\cite[preprint, Section~4, (4.2)--(4.4)]{Joye} after removal of the scalar
term. Indeed, with $t=x+1$ and $Q=\diag(1,-1)$,
\[
 Q\bigl(A(x)-KxI\bigr)Q^{-1}
 =Q\begin{pmatrix}t&1\\-t^2&-t\end{pmatrix}Q^{-1}
 =\begin{pmatrix}t&-1\\t^2&-t\end{pmatrix}.
\]
For input $e_1$ at $t=0$, Joye's formula gives the first
component $\cosh(t/\sqrt\eps)$ on $[0,1]$. The same formula
holds before conjugation since $Q$ fixes $e_1$ and preserves
the first coordinate.

\begin{proof}[Remaining lower bounds in Theorem~\ref{thm:main}]
For $m=1$, first work in dimension two. Let $J_0$ generate
counterclockwise rotations $R(t)$ at unit speed, and put
$D=\diag(1,-1)$. For $s\le1$ use
\[
 A(x)=J_0+d R(x/\eps)D R(-x/\eps),\qquad 0\le x\le1 .
\]
The oscillatory term has increments bounded by
$Cd\min\{1,|\Delta x|/\eps\}$, so the $C^s$ norm is bounded.
The eigenvalues are $\pm\ii\sqrt{1-d^2}$, but the generator
in the rotating frame is $dD$. Hence
$\eps\log\|U(1,0)e_1\|=d$. Taking instead $d=1/2$ shows why
equicontinuity matters even when the roots stay a fixed
distance apart in the complex plane. Their real parts coincide.
For $s>1$ the constant matrix
$\left(\begin{smallmatrix}0&2\\0&-1\end{smallmatrix}\right)$
has $\alpha_1=0$ and $\|U(1,0)e_2\|\to2$.

For $n>m\ge2$ choose $1\le l<m$ with $0\le j-l\le n-m$.
Adjoin $j-l$ distinct scalar rates above all those in
Theorem~\ref{thm:examples} and $n-m-(j-l)$ below, separated by
fixed gaps. Wedging the $l$-dimensional test with all the upper
directions adds exactly their integrated rates on both sides.
For $m=1$ make the same extension from the two-dimensional
example with $l=1$ and $n-2$ additional directions.
\end{proof}

\subsection{A fixed path with exceptional multiple roots}
For a fixed path in the regime $d=\eps^{1/m}$ we can localize
the part of the proof that costs this much.

\begin{proposition}\label{prop:null}
Suppose $m\ge2$, $s\ge m/(m-1)$ and $A$ in \eqref{eq:class}
is independent of $\eps$. If the set where some eigenvalue has
multiplicity $m$ has measure zero, then uniformly for $t\le x$,
\[
 \eps\log\|\wed j U(x,t)\|\le S_j(x,t)+o(\eps^{1/m}).
\]
\end{proposition}
\begin{proof}
In \eqref{eq:mesh} the groups of size $2\le k<m$ together
contribute $O(\sum_{2\le k<m}(d^{1-k}+d^{-k/s}))=o(d^{1-m})$
to the integral, by Lemma~\ref{lem:variation}. For each group
of size $m$ the function
$|(w_g(A))'|/|w_g(A)|^{1/m}$ is integrable by the same lemma
and monotone convergence, including at $s=m/(m-1)$. Set the
quotient to zero where both terms vanish.

The exceptional set is compact by continuity of the multiset
of roots. Given $\xi>0$, cover it by finitely many intervals
on which the total integral of these functions, $\|A'\|$ and
$1$ is less than $\xi$. On their union the proof of
\eqref{eq:upper} at $R=2$ costs at most $C\xi d+o_\xi(d)$.
Indeed the integrated $C\eta$ error is $O(\xi d)$, the changes
of norm cost at most $C\eps\xi d^{1-m}+o_\xi(d)$ and the end
factors cost $O_\xi(\eps|\log d|)$. On the compact complement
the disk condition holds with $m-1$ and some positive radius.
Now $\theta_{m-1}(s)>1/m$. Multiplying subinterval propagators
and then letting $\xi$ tend to zero proves the assertion.
\end{proof}

\subsection{Uniformly bounded frozen exponentials}
A bound on the frozen exponentials can improve the rate even
at high multiplicity. Assume $A$ is continuous, $\|A\|\le M$ and
\begin{equation}\label{eq:semigroup}
 \|e^{u(A(x)-\alpha_1(A(x))I)}\|\le K
                  \qquad (u\ge0,\ x\in[a,b]).
\end{equation}
Defective blocks below the leading real part are allowed.
For all exterior degrees we use the stronger hypothesis that
each $A(x)$ is diagonalizable with condition number at most $K$.
The diagonalizers need not be continuous.

\begin{theorem}\label{thm:semigroup}
Let $Q$ be piecewise polynomial of degrees at most $p_i$ on
finitely many intervals, with $\|Q-A\|_\infty\le h\le1$, and let
$V_\zeta$ be the evolution of $Q+\zeta(A-Q)$. For $|\zeta|\le R$,
$R\ge1$, and $P_0=\sum_i(1+p_i)$,
\begin{equation}\label{eq:semibound}
 e^{-S_j(x,t)/\eps}\|\wed j V_\zeta(x,t)\|
       \le C\exp(CP_0+C R h/\eps)
       \qquad (a\le t\le x\le b)
\end{equation}
for $j=1$ under \eqref{eq:semigroup}, and for $1\le j\le n$
under uniform diagonalizability. The constant depends only on
$n,K,M,L$.
\end{theorem}

In Appendix~\ref{app:metric} we select a metric near each value
of $Q$ with total variation $O(P_0)$. For a polynomial path of
bounded degree we may take $Q=A$ and obtain a bounded normalized
evolution. For general $Q$, Cauchy's estimate as in \eqref{eq:tail}
applies with the polynomial background evolution. Choosing the
degrees and number of pieces also gives the following sharp rates.

\begin{corollary}\label{cor:better}
Under the respective hypotheses and for the degrees $j$ of
Theorem~\ref{thm:semigroup}, \eqref{eq:upper} holds with
\begin{align}
 d&=\eps^{s/(1+s)}
 &&\text{if }\|A\|_{C^{k,\beta}}\le M,\quad s=k+\beta,\quad
        k\ge0,\quad0<\beta\le1,\label{eq:finite}\\
 d&=\eps(\log(1/\eps))^\tau
 &&\text{if }\|A^{(k)}\|_\infty\le M L_0^k(k!)^\tau
         \quad(k\ge0),\quad\tau\ge1.\label{eq:gevrey}
\end{align}
For every $1\le j<n$ both orders are sharp even under uniform
diagonalizability.
\end{corollary}
\begin{proof}
For \eqref{eq:finite}, Taylor polynomials of degree $k$ on
intervals of length $\eps^{1/(1+s)}$ give $h=O(d)$ and
$P_0=O(d/\eps)$. For \eqref{eq:gevrey} let
$p=\lceil\log(1/\eps)\rceil$ and use degree $p-1$ on intervals
of length $c p^{1-\tau}$. The remainder is at most $M(L_0c)^p$
since $p!\le p^p$. Thus $h=O(\eps)$ for small fixed $c$ and
$P_0=O(p^\tau)$. Use \eqref{eq:semibound} with $R=1$.

For the lower bounds take $b_0>1$ and
\[
 B=\begin{pmatrix}0&-b_0\\1/b_0&0\end{pmatrix},
 \qquad A(x)=\eps\omega R(\omega x)B R(-\omega x)
 \quad (0\le x\le1),
\]
where $R(t)$ is the counterclockwise rotation through angle $t$
and $J_0=R'(0)$ as in Section~\ref{sec:sharp}.1.
The eigenvalues are imaginary and
the eigenbases uniformly conditioned. In the rotating frame
$\eps\omega(B-J_0)$ has positive eigenvalue
$\eps\omega\sqrt{(b_0-1)(1-1/b_0)}$. A corresponding unit
eigenvector at entry realizes this rate. Take $\omega=d/\eps$
in \eqref{eq:finite}. The increments of the $k$th derivative
are bounded by $C\eps\omega^{k+1}\min\{1,\omega|\Delta x|\}$,
and $\eps\omega^{1+s}=1$. For
\eqref{eq:gevrey} take $\omega=c_1(\log(1/\eps))^\tau$.
The derivatives have norms at most $C\eps\omega(2\omega)^k$,
and $(2\omega)^k/(k!)^\tau\le e^{\tau(2\omega)^{1/\tau}}$.
This suffices for small $c_1$. As at the end of
Section~\ref{sec:sharp}.1, adjoin $j-1$ separated scalar rates
above the pair and $n-j-1$ below it to obtain degree $j<n$.
\end{proof}

\section{First return and separated terminal groups}\label{sec:return}

Theorem~\ref{thm:examples} gives a first return earlier than
the zero of $S$. A small signed projection can also delay a
return by a finite distance. We first give a test using the full
transfer, then prepare a second test using one terminal matrix
and the dynamics within separated groups.

\subsection{A level test for one incident vector}
Write $U_x=U(x,a)$ for the rest of the paper and take
$y(a)=\delta v$ with $\|v\|=1$ and
$\delta>0$. By linearity, return to $\|y\|=\delta$ means
$\|U_xv\|=1$. Assume $\|U_xv\|<1$ for $a<x\le a_0$, with
$a_0>a$. A sufficient condition is $\sym A\le-\kappa I$ there
for $\kappa>0$. Even a negative frozen spectrum together with
initial decrease is insufficient. For
$A=\left(\begin{smallmatrix}-1&10\\0&-1\end{smallmatrix}\right)$
and $v=e_2$, $\|e^{uA}v\|^2$ has derivative $-2$ at zero and
value $101e^{-2}>1$ at $u=1$.

The scaled logarithm and first hit, including tangencies, are
\begin{equation}\label{eq:hit}
 f(x)=\eps\log\|U_xv\|=S(x,a)-\mathcal L(x,a;v),\qquad
 x_e=\inf\{x\in[a_0,b]: f(x)\ge0\}.
\end{equation}
Use $\inf\varnothing=+\infty$. Let the physical time satisfy
$\eps T'=k(x)>0$, $T(a)=0$, with $k$ bounded and integrable.
For instance, if $\dot x=\eps g(x)>0$, then $k=1/g$ and $A$
is the fast coefficient divided by $g$. Write $T_e=T(x_e)$
when the hit exists.

\begin{proposition}\label{prop:hit}
Suppose $|\widehat f-f|\le h$ on $[a_0,b]$. Then, taking the
infima on this interval,
\begin{equation}\label{eq:bracket}
 \inf\{x:\widehat f(x)\ge-h\}\le x_e
 \le \inf\{x:\widehat f(x)\ge h\}.
\end{equation}
Under \eqref{eq:class} the choice
$\widehat f=\eps\log\|T_{1,N}(\cdot,a)v\|$ from
\eqref{eq:degree} admits $h=2\eps e^{-K/\eps}$. Using values
at samples within distance $\Delta$ adds at most $M\Delta$
to the error.

If $f<0$ on $[a_0,p]$ and $\sym A\ge\kappa I$ on $[p,b]$,
then a hit exists exactly when $f(b)\ge0$ and is unique.
For any $z\in[p,b]$ with $|f(z)|\le h$, a finite hit satisfies
\begin{equation}\label{eq:clock}
 |x_e-z|\le h/\kappa,\qquad
 |T_e-T(z)|\le\frac{\|k\|_\infty h}{\eps\kappa},\qquad
 \|w(x_e)-w(z)\|\le\frac{2Mh}{\eps\kappa},
 \qquad w(x)=\frac{U_xv}{\|U_xv\|}.
\end{equation}
Existence follows already from this residual bound when
$p+h/\kappa\le z\le b-h/\kappa$.
\end{proposition}
\begin{proof}
The level set inclusions give \eqref{eq:bracket}. Apply
\eqref{eq:relative} and $|\log(1+t)|\le2|t|$ for $|t|\le1/2$.
Direct differentiation gives
$f'=\Re(w^*Aw)$ and $\eps w'=Aw-f'w$. Thus $|f'|\le M$,
$\|w'\|\le 2M/\eps$ and $f'\ge\kappa$ on the outward interval.
Integration gives the assertions.
\end{proof}

By \eqref{eq:upper}, $S(x,a)\le-\eta<0$ on $[a_0,p]$ suffices
for $f<0$ on $[a_0,p]$ at small $\eps$. For a hit
of higher order, if
\[
 f(x)\le-\lambda\min\{r,x_e-x\}^\nu\quad(a_0\le x<x_e),
 \qquad f(x_e+t)\ge\lambda t^\nu\quad(0<t\le r)
\]
with $\lambda,r,\nu>0$ and $x_e+r\le b$, both bounds in
\eqref{eq:bracket} are within $(2h/\lambda)^{1/\nu}$ when
$2h<\lambda r^\nu$. For odd positive integers $\nu$, shifting
$t^\nu$ to $t^\nu-h$ moves the zero by $h^{1/\nu}$. At tangency even continuity of the first
hit can fail. In the scalar equation on $[0,3]$ take
$A=f'$ with $f=x(x-1)^2(x-2)+\xi x$. The first hit is at $1$
for $\xi=0$ and tends to $2$ as $\xi\uparrow0$ through negative
values.

\subsection{Exact block evolution on the last interval}
Suppose the last part of the passage has gaps in real part
between groups. Evaluating $U_x=U(x,b)U_b$ directly can
involve subtracting exponentially large components. We will separate the groups
first and estimate the effect of discarding certain projections
of the terminal rows. The equations within a group must in
general be retained.

Fix $a\le c<b$. On $[c,b]$ assume $A$ is continuously
differentiable with $\|A\|+\|A'\|\le M$. Let $\ell\ge2$ groups
in decreasing order of real parts have cumulative dimensions
$0=q_0<q_1<\cdots<q_\ell=n$. For every $j<\ell$ suppose
\begin{equation}\label{eq:gap}
 g_j(x)=\alpha_{q_j}(A(x))-\alpha_{q_j+1}(A(x))\ge g>0,\qquad
 G_j(x)=\int_c^x g_j(t)\dd t .
\end{equation}
Within a group the real parts can differ by order one.
For a block matrix $Z$ write $[Z]_0$ for the block diagonal
part and $[Z]_1=Z-[Z]_0$.

\begin{lemma}\label{lem:graph}
Under \eqref{eq:gap} there is a continuously differentiable
frame $P$ for the spectral groups with $P,P^{-1},P'$ uniformly
bounded. For any such frame, put
$\Lambda=P^{-1}AP=\diag(\Lambda_i)$ and $D=P^{-1}P'$.
For all sufficiently small $\eps$ one can construct
\begin{equation}\label{eq:factor}
 B=P(I+K),\qquad U_x=B(x)V(x)X,\qquad
 V=\diag(V_i),\qquad X=B(c)^{-1}U_c ,
\end{equation}
where $V(c)=I$, $\|K\|\le C\eps$, $K_{ii}=0$,
$K_{ij}(c)=0$ for $i>j$, and $K_{ij}(b)=0$ for $i<j$.
The exact diagonal equations are
\begin{equation}\label{eq:blocks}
 \eps V_i'=(\Lambda_i-\eps D_{ii}-\eps(DK)_{ii})V_i .
\end{equation}
For $c\le p\le x\le b$ and $i>j$ there is a uniform $\lambda>0$
such that
\begin{equation}\label{eq:decay}
 \|V_i(x)V_i(p)^{-1}\|\ \|V_j(p)V_j(x)^{-1}\|
 \le C e^{-\lambda(x-p)/\eps}.
\end{equation}
\end{lemma}
\begin{proof}
We construct a frame, bound the linear equations between blocks,
and solve for $K$ with the specified end conditions.

\step{Step 1. Frame.}
Locally one may use fixed contours at uniformly positive distance
from the spectrum, by \eqref{eq:gap} and Lemma~\ref{lem:roots}.
The spectral projections and their derivatives are bounded by
the resolvent formula. The orthogonal projection $P_i$ onto each
range has the same bounds. Indeed, applying the spectral projection
to an orthonormal basis at a nearby point gives a matrix $Q$ with
$Q^*Q$ close to the identity, and $P_i=Q(Q^*Q)^{-1}Q^*$.
Transport an initial orthonormal basis by $S_i'=[P_i',P_i]S_i$.
This generator is skew-Hermitian and
$[[P_i',P_i],P_i]=P_i'$ by $P_i P_i'P_i=0$. Hence the transport
preserves orthonormality and carries the initial range onto the
current one. Concatenate the $S_i$. The inverse is bounded since
the spectral projections are bounded.

\step{Step 2. Decay between blocks.}
For $i>j$, the operator $\mathcal D_{ij}Z=\Lambda_i Z-Z\Lambda_j$
on rectangular matrices has spectral abscissa at most $-g$ by
triangularization. Its frozen exponential for time $u\ge0$ is
bounded by $C e^{-gu/2}$. In Schur form for the Frobenius
inner product, iterating the strictly upper triangular terms
costs at most
$\sum_{k=0}^{n^2-1}(Cu)^k/k!$ times $e^{-gu}$. Fix a time at
which the bound is below $1/4$. Since the derivatives of $\Lambda_i$ are
bounded, in fast time $x/\eps$ the operator varies by $O(\eps)$
over this length. Even with a
uniform $O(\eps)$ perturbation, variation of constants bounds
the actual transfer over this length by $1/2$ for small $\eps$.
Subdivision and a bounded factor on the remaining interval give
$C e^{-\lambda(x-p)/\eps}$ forward. For $i<j$ we have the
corresponding backward estimate. Applied to the corrected
blocks in \eqref{eq:blocks}, the forward map is
\[
 Z\longmapsto V_i(x)V_i(p)^{-1} Z V_j(p)V_j(x)^{-1}.
\]
Testing rank-one matrices formed from maximizing singular vectors
gives the product in \eqref{eq:decay}.

\step{Step 3. Off-diagonal terms.}
Substitution into \eqref{eq:system} gives \eqref{eq:blocks} and
\begin{equation}\label{eq:riccati}
 K'=\eps^{-1}[\Lambda,K]-[D(I+K)]_1+K[D(I+K)]_0 .
\end{equation}
Integrate the last two terms against the linear propagators of
Step~2 from $c$ for $i>j$ and from $b$ for $i<j$. The integral of
$C e^{-\lambda|x-t|/\eps}$ in $t$ is $O(\eps)$. Thus the integral
operator on continuous off-diagonal matrices sends zero to
$O(\eps)$ in the supremum norm and has Lipschitz constant
$O(\eps)$ on the unit ball. Its fixed point has the required
size and end conditions. Now $I+K$ is invertible and uniqueness
gives \eqref{eq:factor} and \eqref{eq:blocks}.
\end{proof}

In $P(b)^{-1}U_b=(I+K(b))V(b)X$ the factor $I+K(b)$
is unit block lower triangular. We remove this factor exactly
by projecting each row off the preceding row blocks.

\begin{construction}\label{con:rows}
For invertible $Z$ let $Z_i$ be its $i$th row block.
Let $\Pi_{<i}$ act on the right as the orthogonal projection
onto the span of all preceding rows, in the Hermitian inner
product on rows. Stack the blocks
\begin{equation}\label{eq:rows}
 \mathcal R_i(Z)=Z_i(I-\Pi_{<i})
 \qquad\text{to form }\mathcal R(Z).
\end{equation}
With the frame of Lemma~\ref{lem:graph} set
\begin{equation}\label{eq:predict}
 R=\mathcal R(P(b)^{-1}U_b),\quad H_i(x)=V_i(x)V_i(b)^{-1},
 \quad Y(x)=P(x)\diag(H_i(x))R .
\end{equation}
\end{construction}

Within each block the rows are left together.
There is a unique unit block lower triangular $L(Z)$ with
$Z=L(Z)\mathcal R(Z)$ by independence of the rows.
Adding earlier row blocks to later ones preserves $\mathcal R$.
Left multiplication by a block diagonal invertible matrix acts
by the same multiplication on $\mathcal R$, since it preserves
each preceding row span. Thus \eqref{eq:factor} implies
\begin{equation}\label{eq:identity}
 R=V(b)\mathcal R(X),\qquad
 U_x=B(x)\big[V(x)L(X)V(x)^{-1}\big]\diag(H_i(x))R .
\end{equation}
Only $U_b$ and $A$ on $[c,b]$ enter \eqref{eq:predict} once
the frame is chosen. For general groups, computing $H_i$ still
requires solving \eqref{eq:riccati} with the two end conditions
in Lemma~\ref{lem:graph}, then \eqref{eq:blocks}.
We next bound the middle factor of
\eqref{eq:identity} and its inverse.

\section{Volume tests for recovery from terminal rows}
\label{sec:recovery}

The prediction \eqref{eq:predict} uses the signed terminal rows.
We test its accuracy by comparing volumes. A large coefficient
in $L(X)$ can offset the separation of two groups. To bound it
and the corresponding entry of $L(X)^{-1}$ we replace one row
in two different volumes.

Bochi and Gourmelon \cite[preprint, Theorem~A]{BG} characterize
domination for continuous bundle automorphisms over a homeomorphism
of a compact space by a uniform exponential gap in the singular
values of the iterates. Kuptsov and Parlitz
\cite[preprint, Section~IV.B]{KP} use triangular factorizations
of pairings of Lyapunov bases to compute covariant vectors.
Here we have one finite passage and seek accuracy for all inputs.

\subsection{Two volume measurements}
Retain \eqref{eq:gap} and Construction~\ref{con:rows}. For
$q=q_j$, $j<\ell$, let $W_j^b$ be the Euclidean volume of the
first $q$ rows of $P(b)^{-1}U_b$. Choose any
$M_j\ge\|\wed q U_c\|$. We compare two losses,
\begin{equation}\label{eq:costs}
 \gamma_j=S_q(b,c)+\eps\log\frac{M_j}{\|\wed q U_b\|},
 \qquad
 \widehat\gamma_j=S_q(b,c)+\eps\log\frac{M_j}{W_j^b}.
\end{equation}
Thus $\gamma_j$ uses the largest volume and $\widehat\gamma_j$
uses specified rows. Under \eqref{eq:class}, Theorem~\ref{thm:main}
allows $M_j=\exp((S_q(c,a)+C d)/\eps)$ without a splitting on
$[a,c]$. The subscripts $\le j$ and $>j$ select the diagonal
blocks of $V$ or row blocks of $X$ on either side of $q_j$.
Put
\begin{equation}\label{eq:Q}
 \begin{aligned}
 \chi_j(x)&=\|V_{>j}(x)\|\,\|V_{\le j}(x)^{-1}\|,\\
 Q(x)&=\max_{j<\ell}e^{(\gamma_j)_+/\eps}\chi_j(x),&
 \widehat Q(x)&=\max_{j<\ell}e^{(\widehat\gamma_j)_+/\eps}\chi_j(x).
 \end{aligned}
\end{equation}
The growth within individual groups is included in $\chi_j$.
Let $J_q(x)$ be the volume of the first $q$ columns of $P(x)$.
We use $D=P^{-1}P'$ as in Lemma~\ref{lem:graph}.

\begin{theorem}\label{thm:recovery}
Under the hypotheses of Lemma~\ref{lem:graph} there are uniform
$C,\lambda,c_*>0$ with the following properties. For every
$x\in[c,b]$ the singular values of $\diag(H_i(x))R$ form the
multiset union of those of the row blocks $H_i(x)R_i$.
For $c\le p\le x\le b$,
\begin{equation}\label{eq:Qdecay}
 Q(x)\le C e^{-\lambda(x-p)/\eps} Q(p).
\end{equation}
The same decay estimate holds for $\widehat Q$.

If $Q(p)\le c_*$ at some $p\in[c,b]$, possibly $p=b$, then
for every $x\in[c,b]$ and $v\ne0$,
\begin{align}
 \max_{\nu=\pm1}\|(U_xY(x)^{-1})^\nu-I\|
   &\le C(\eps+Q(x)),\label{eq:recovery}\\
 \left|\eps\log\frac{\|U_xv\|}{\|Y(x)v\|}\right|
   &\le C\eps^2+\eps\log(1+C Q(x)).\label{eq:log}
\end{align}
With $\widehat Q$ in place of $Q$,
\eqref{eq:recovery}--\eqref{eq:log} hold throughout $[c,b]$
without any smallness assumption. For either measurement,
using $B(x)$ in place of $P(x)$ at the output in
\eqref{eq:predict} removes the term $C\eps$ in \eqref{eq:recovery}.

If $Q(p)\le c_*$ and $c\le p\le x\le b$, then for each
$q=q_j$, including $q=n$,
\begin{equation}\label{eq:volume-ratio}
 \frac{\|\wed q U_x\|}{\|\wed q U_b\|}
 =\frac{J_q(x)}{J_q(b)}
 \exp\left(-\frac{S_q(b,x)}{\eps}
   +\int_x^b\Re\tr D_{1:q,1:q}(t)\dd t\right)
 \big(1+O(\eps+Q(x))\big).
\end{equation}
If $Q(p)\le c_*$ and $c\le p\le x\le b$, the singular values
of the blocks $H_i(x)R_i$ are strictly ordered across groups.
At each proper cut the ratio of the smallest preceding to the
largest following singular value is at least $1/(C Q(x))>1$.
For specified rows, if $\widehat Q(p)\le c_*$ and
$c\le p\le x\le b$, both \eqref{eq:volume-ratio} and this
strict ordering hold with $\widehat Q$ in place of $Q$.
\end{theorem}

\begin{proof}
We pass from terminal measurements to rows of $X$, estimate
the triangular factors and then compare singular values.

\step{Step 1. Volume of the leading rows.}
From \eqref{eq:decay}, multiplying by
$\|V_i(p)\|\|V_l(p)^{-1}\|$ for $i>j\ge l$ and maximizing gives
$\chi_j(x)\le C e^{-\lambda(x-p)/\eps}\chi_j(p)$.
This proves \eqref{eq:Qdecay} for both choices.
For $q=q_j$ let $w_j$ be the volume of $X_{\le j}$ and put
$D_j^V(x)=|\det V_{\le j}(x)|$. By \eqref{eq:blocks},
\begin{equation}\label{eq:detV}
 \log D_j^V(x)=\frac{S_q(x,c)}{\eps}
 -\int_c^x\Re\tr D_{1:q,1:q}(t)\dd t+O(\eps).
\end{equation}
We have $W_j^b=D_j^V(b)w_j$, since the first $q$ rows undergo
a shear of determinant one at $b$. As $X=B(c)^{-1}U_c$,
\begin{equation}\label{eq:wbound}
 \frac{\|\wed q X\|}{w_j}\le C e^{\widehat\gamma_j/\eps}.
\end{equation}

To use $\gamma_j$ instead, consider the exterior matrix
$\wed q(V(x)X)$. The row indexed by the first $q$ coordinates
has norm $D_j^V(x) w_j$. For $k\ge1$ the part with $k$ indices
after the cut has norm bounded by
\begin{equation}\label{eq:other}
 D_j^V(x)\,\chi_j(x)^k\|\wed q X\| .
\end{equation}
Indeed the product of the largest $q-k$ singular values of
$V_{\le j}$ is at most $D_j^V\|V_{\le j}^{-1}\|^k$.
At $b$ the full exterior norm is at least
$C^{-1} D_j^V(b)e^{-\gamma_j/\eps}\|\wed q X\|$ by \eqref{eq:costs},
\eqref{eq:detV} and boundedness of the frames. Thus the ratio
of \eqref{eq:other} to this norm is at most
$C e^{\gamma_j/\eps}\chi_j(b)^k\le C Q(b)$ for $Q(b)\le1$.
If $Q(p)\le c_*$ for some $p\in[c,b]$, then
$Q(b)\le C c_*$ by \eqref{eq:Qdecay}. For $c_*$ sufficiently
small these parts together account for at most half the norm.
The leading row then gives
\eqref{eq:wbound} with $\gamma_j$. We use this notation below,
with the same proof for $\widehat\gamma_j$.
\step{Step 2. The two cuts for row replacement.}
For $i>j$ write the projection of $X_i$ onto the span of
$X_{\le j}$ as $C_{i,j}X_{\le j}$. Replacing a single row of
$X_{\le j}$ by a row of $X_i$ gives
\begin{equation}\label{eq:replace}
 \|C_{i,j}\|\le C\|\wed{q_j}X\|/w_j .
\end{equation}
Indeed, the inner product of the new exterior row with the
old one has modulus equal to the corresponding coefficient
modulus times $w_j^2$, while the new row has norm at most
$\|\wed{q_j}X\|$.

Write $L=L(X)$. The last block of columns of $C_{i,j}$ is
$L_{ij}$. To see this, expand $X_i$ in the mutually orthogonal
row spaces of $\mathcal R_k(X)$. Projection retains the terms
$k\le j$, and conversion back to $X_{\le j}$ is unit block
lower triangular. For the inverse, use
$\mathcal R_i(X)=X_i-C_{i,i-1}X_{<i}$. The blocks of
$-C_{i,i-1}$ are exactly $(L^{-1})_{ij}$ for $j<i$.
These two choices of cut are illustrated in Figure~\ref{fig:rows}.
By \eqref{eq:wbound} and \eqref{eq:replace},
\begin{align}
 \|V_i L_{ij} V_j^{-1}\|
    &\le C e^{\gamma_j/\eps}\chi_j(x),\notag\\
 \|V_i (L^{-1})_{ij} V_j^{-1}\|
    &\le C e^{\gamma_{i-1}/\eps}\chi_{i-1}(x).\label{eq:two-cuts}
\end{align}
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex]
\foreach \dx/\k in {0/2,7.1/3}{
  \begin{scope}[shift={(\dx,0)}]
  \ifnum\k=2
    \node at (1.8,.5) {$L_{42}$};
  \else
    \node at (1.8,.5) {$(L^{-1})_{42}$};
  \fi
  \foreach \r in {1,2,3,4}{
    \pgfmathsetmacro{\yy}{-.62*(\r-1)}
    \ifnum\r>\k
      \draw[black!58] (0,\yy) rectangle (3.6,\yy-.62);
    \else
      \draw[draw=deepblue,fill=deepblue!8] (0,\yy) rectangle (3.6,\yy-.62);
    \fi
    \node at (1.8,\yy-.31) {$X_{\r}$};
  }
  \draw[deepblue,very thick] (-.12,0)--(-.28,0)--(-.28,-.62*\k)--(-.12,-.62*\k);
  \node[left] at (-.32,-.31*\k) {$q_{\k}$};
  \draw[burnt,densely dashed,very thick] (2.95,-.91)--(3.6,-.91);
  \draw[burnt,very thick,->] (2.95,-2.18)--(4.14,-2.18)
     .. controls (4.62,-2.18) and (4.62,-.91) .. (4.14,-.91)--(3.64,-.91);
  \end{scope}
}
\end{tikzpicture}
\caption{Replacing a row of $X_2$ by a row of $X_4$ in two different volumes.}
\label{fig:rows}
\end{figure}

Thus $Z=VLV^{-1}$ satisfies
$\|Z-I\|+\|Z^{-1}-I\|\le C Q(x)$ even when $Q(x)$ is large.
By \eqref{eq:identity},
\[
 U_xY(x)^{-1}=(B(x)P(x)^{-1})(P(x)ZP(x)^{-1}).
\]
The first factor and its inverse differ from $I$ by $O(\eps)$.
The second and its inverse differ from $I$ by $O(Q(x))$.
This gives \eqref{eq:recovery}. Both norms of the product and
its inverse are at most $(1+C\eps)(1+C Q(x))$, proving
\eqref{eq:log}. With output frame $B$ the ratio is $BZB^{-1}$.

\step{Step 3. Volumes and singular values.}
Suppose $Q(p)\le c_*$ and $p\le x\le b$. Then
$Q(b)\le C Q(x)$ and $Q(x)\le C c_*$ by \eqref{eq:Qdecay}.
The same bounds hold for $\widehat Q$ if $\widehat Q(p)\le c_*$.
For small enough $c_*$, \eqref{eq:wbound} and \eqref{eq:other}
show that the part beyond the leading exterior row at $x$ costs
$O(Q(x))$ relative to that row. Multiplication by $\wed q B(x)$
maps its coordinate vector to a wedge of norm
$J_q(x)+O(\eps)\ge c'>0$. Thus
\[
 \|\wed q U_x\|=J_q(x)D_j^V(x) w_j
                   (1+O(\eps+Q(x))).
\]
For $q=n$ this follows directly with $w_\ell=|\det X|$.
Taking the ratio at $x$ and $b$ gives \eqref{eq:volume-ratio}
by \eqref{eq:detV} and $Q(b)\le C Q(x)$.

Let $s_j$ be the smallest singular value of $X_{\le j}$.
For $i\le j$ the least singular value of $\mathcal R_i(X)$
is at least $s_j$. A unit row combination in that block,
after subtracting earlier rows, has coefficient norm at least
one in $X_{\le j}$. For $l>j$,
\[
 \|\mathcal R_l(X)\|\le s_j\|\wed q X\|/w_j .
\]
Indeed rotate the first $q$ rows unitarily to be orthogonal,
with last row of length $s_j$. Replace that row by a unit
combination of rows of $X_l$. Its new volume is at most
$\|\wed q X\|$ and at least $w_j/s_j$ times the length
remaining after projection off all rows preceding block $l$.
Taking the supremum gives the bound. Multiplication by the
corresponding blocks of $V$ now bounds the ratio of any later
to any earlier singular value by
$C\chi_j(x)e^{\gamma_j/\eps}\le C Q(x)$. With specified rows
we use \eqref{eq:wbound} directly and obtain $C\widehat Q(x)$.
Decreasing $c_*$ gives strict ordering on $[p,b]$ under the
respective test at $p$. The lists combine on all of $[c,b]$
because the row spaces of the blocks of
$\diag(H_i)R=V(x)\mathcal R(X)$ are mutually orthogonal.
\end{proof}
\subsection{Sufficient margins and quadrature for simple pairs}
The quantities $\chi_j$ can be used as measured, or bounded
by the integrated gaps. We now quantify the difference between
a general group and a real line or conjugate pair.

\begin{corollary}\label{cor:margins}
Let $r$ be the largest group size in Lemma~\ref{lem:graph}.
Put $\Delta=\eps^{1/(r+1)}$ for $r\ge2$ and $\Delta=\eps$
for $r=1$. For $c\le x\le b$,
\begin{equation}\label{eq:rough}
 \chi_j(x)\le \exp\big((-G_j(x)+C\Delta)/\eps\big).
\end{equation}
For real $A$ with two bounded continuous derivatives on $[c,b]$,
pairwise distances between eigenvalues uniformly positive, and
groups consisting of real lines or conjugate pairs, one has
$\chi_j(x)\le C e^{-G_j(x)/\eps}$. In this case choose a complex
eigenbasis $P$ with conjugate columns in each pair and bounded
$P,P^{-1},P',P''$. Compute $R$ in this frame by
\eqref{eq:predict}. With $\lambda_l$ in column order, put
\begin{equation}\label{eq:phase}
 Y(x)=P(x)F(x)R,\qquad
 F(x)=\diag_l\exp\left(-\int_x^b
       \left(\frac{\lambda_l(t)}{\eps}-D_{ll}(t)\right)\dd t\right).
\end{equation}
For this $Y$, \eqref{eq:recovery}--\eqref{eq:log} hold for all
$x\in[c,b]$ and $v\ne0$ if $Q(p)\le c_*$ at some $p\in[c,b]$.
They hold on the same interval with $\widehat Q$ in place of
$Q$ without a smallness test.

Write $\nu_i$ for the common real part in group $i$.
For $c\le p\le x\le b$, if $Q(p)\le c_*$ or
$\widehat Q(p)\le c_*$, then
\begin{align}
 \eps\log\|U_xv\|&=\max_i\left(\eps\log\|R_i v\|
                 -\int_x^b\nu_i(t)\dd t\right)+O(\eps)
                  &&(v\ne0),\label{eq:max}\\
 \eps\log\|\wed k U_x\|&=\eps\log\|\wed k U_b\|-S_k(b,x)+O(\eps)
                  &&(1\le k\le n).\label{eq:partial}
\end{align}
\end{corollary}
\begin{proof}
Each block $\Lambda_i$ is uniformly Lipschitz. For block size
$r_i\ge2$ apply Theorem~\ref{thm:main} to \eqref{eq:blocks},
using $m=r_i$ and viewing the last two terms as an $O(\eps)$
perturbation. The perturbation costs $O(\eps^{2/(r_i+1)})$
in the scaled logarithm, within the error
$O(\eps^{1/(r_i+1)})$. The same holds backwards with the
negative generator in reversed time. A scalar costs $O(\eps)$.
On the two sides of cut $q_j$ the upper rates are
$\alpha_{q_j+1}$ forward and $-\alpha_{q_j}$ backward. This
proves \eqref{eq:rough}.

For the simple spectrum, construct the eigenbasis as in Step~1
of Lemma~\ref{lem:graph} on individual eigenlines. A second
derivative of the projections is bounded by differentiating
the resolvent again. After division by
$\exp(\int_c^x\nu_i/\eps)$ the leading generator is
skew-Hermitian and the other terms in the unscaled derivative
are bounded. This proves the sharper estimate for $\chi_j$ in
both directions of propagation. For any other admissible frame
$P S$ with $S=\diag(S_i)$, the corresponding solution of
\eqref{eq:riccati} is $S^{-1}KS$ by substitution and uniqueness.
Then $V_i(x)$ becomes $S_i(x)^{-1}V_i(x)S_i(c)$, so $\chi_j$
changes by at most bounded factors.

Within a pair the substitution $I+\eps T$ with $T_{ll}=0$ and
$T_{lk}=D_{lk}/(\lambda_l-\lambda_k)$ for $l\ne k$ removes the
off-diagonal part of $-D_{ii}$ up to $O(\eps)$ in the unscaled
derivative. Indeed the commutator with the diagonal eigenvalue
matrix gives the off-diagonal part of $D_{ii}$, and $T,T'$ are
bounded. The two diagonal evolutions have equal modulus by
conjugacy. Hence conjugating the residual by that evolution
preserves its $O(\eps)$ norm. Integration and the two end changes
give $H_i(x)=(I+O(\eps))F_i(x)$, also valid directly on a line.
The error thus acts on the left and preserves the bounds in
\eqref{eq:recovery}--\eqref{eq:log}.

Under either test at $p$, the corresponding quantity in
\eqref{eq:Q} is bounded on $[p,b]$ by \eqref{eq:Qdecay}.
Taking norms in \eqref{eq:phase} and using \eqref{eq:log}
gives \eqref{eq:max}. For
\eqref{eq:partial}, use the group ordering in
Theorem~\ref{thm:recovery} at $x$ and $b$. Each singular value
of row block $i$ changes by the factor
$\exp(-\int_x^b\nu_i/\eps)$ up to bounded factors. The end
frames and their inverses are bounded. Taking the largest $k$
singular values proves the result even when $k$ cuts a pair.
\end{proof}

For a fixed margin $\sigma>0$, $\gamma_j\le G_j(p)-\sigma$
at all cuts gives $Q(x)\le e^{-3\sigma/(4\eps)}$ on $[p,b]$
for small $\eps$.
Indeed $\gamma_j\ge-C\eps$ by \eqref{eq:detV} and
\eqref{eq:other}, since $\chi_j(b)\le C$ by
\eqref{eq:decay} at $p=c$. The same lower bound for $\widehat\gamma_j$
follows from \eqref{eq:wbound}. Thus \eqref{eq:rough} gives
the stated bound on $Q$. The ratios across successive
groups of singular values in Theorem~\ref{thm:recovery} are
therefore at least $e^{\sigma/(2\eps)}$. With output frame
$B$ the error in \eqref{eq:recovery} is $O(e^{-\sigma/(2\eps)})$.
The same conclusions hold under
$\widehat\gamma_j\le G_j(p)-\sigma$ at every cut, using
$\widehat Q$ throughout.
For example, if
$\eps\log\|\wed{q_j} U_b\|=S_{q_j}(b,a)+o(1)$ in
\eqref{eq:class}, taking the bound from Theorem~\ref{thm:main}
for $M_j$ gives $\gamma_j=o(1)$ and permits any fixed $p>c$.

For a transverse hit the required margin can be much smaller.
If $Q(p)=O(\eps)$ or $\widehat Q(p)=O(\eps)$, the error in
\eqref{eq:log} is bounded by $h=C\eps^2$ throughout $[p,b]$.
Assume $\|U_xv\|<1$ for $a<x\le a_0$, $f<0$ on $[a_0,p]$
and $\sym A\ge\kappa I$ on $[p,b]$. If a hit exists, any $z\in[p,b]$ with
$\|Y(z)v\|=1$ gives
\begin{equation}\label{eq:return}
 x_e=z+O(\eps^2),\qquad T_e=T(z)+O(\eps),\qquad
 w(x_e)=Y(z)v+O(\eps).
\end{equation}
For the direction combine \eqref{eq:clock} and \eqref{eq:recovery}.
By Proposition~\ref{prop:hit}, $p+h/\kappa\le z\le b-h/\kappa$
already ensures existence. This includes every $z$ a fixed
positive distance from both endpoints.

For lines and simple pairs in Corollary~\ref{cor:margins},
a sufficient condition for $Q(p)=O(\eps)$ is that at every cut
\begin{equation}\label{eq:margin}
 G_j(p)-(\gamma_j)_+\ge\eps\log(1/\eps)-C_0\eps
\end{equation}
with fixed $C_0$. For $r\ge2$ in general, $C\Delta$ suffices
on the right with $C$ large. Both criteria give
$\widehat Q(p)=O(\eps)$ when applied to $\widehat\gamma_j$.

If we assume only $(\gamma_j)_+\le G_j(p)+C_0\Delta$ at
each cut and $Q(b)\le c_*$, then \eqref{eq:rough} and
\eqref{eq:log} give an $O(\Delta)$ error in the scaled logarithm
on $[p,b]$. For this error bound with specified rows it suffices
that $(\widehat\gamma_j)_+\le G_j(p)+C_0\Delta$ at each cut.
This specified-row error estimate needs no test at $b$.
To infer strict ordering on $[p,b]$ from
Theorem~\ref{thm:recovery}, we use $Q(p)\le c_*$ or
$\widehat Q(p)\le c_*$.

Under \eqref{eq:class} choose $N$ in \eqref{eq:degree} so that
$U_*=T_{1,N}(b,a)$ satisfies $\|U_*-U_b\|\le e^{-(2ML+1)/\eps}$.
For $\widetilde U_x=U(x,b)U_*$, the bounds on $U(x,b)$ and
$U_x^{-1}$ give
\[
 \max\{\|\widetilde U_x U_x^{-1}-I\|,\ \|U_b^{-1}U_*-I\|\}
 \le e^{-1/\eps}.
\]
Use $R_*=\mathcal R(P(b)^{-1}U_*)$ in place of $R$ in
\eqref{eq:predict}, or in \eqref{eq:phase} under its hypotheses,
and denote the predictor by $Y_*$. Let $z_*\in[p,b]$ satisfy
$\|Y_*(z_*)v\|=1$.

Since $\widetilde U_x=U_x(U_b^{-1}U_*)$, it is invertible at
$c$ and solves the same equation on $[c,b]$. Theorem~\ref{thm:recovery}
applies with $M_j$ enlarged by $(1+e^{-1/\eps})^{q_j}$.
Right multiplication by $U_b^{-1}U_*$ changes both largest
volumes and specified row volumes by factors $1+O(e^{-1/\eps})$.
Thus each loss changes by $O(\eps e^{-1/\eps})$ and any
smaller fixed margin persists. If $Q(p)=O(\eps)$ or
$\widehat Q(p)=O(\eps)$, the corresponding estimate persists
as well. By \eqref{eq:recovery}--\eqref{eq:log} and
$\|\widetilde U_xv-U_xv\|\le e^{-1/\eps}\|U_xv\|$ we then have
$|f(z_*)|\le h=C\eps^2$ and $\|U_{z_*}v-Y_*(z_*)v\|=O(\eps)$.
Retain the early exclusion and outward bound for the true
solution. If a true hit exists or
$p+h/\kappa\le z_*\le b-h/\kappa$, then
\eqref{eq:return} holds for the true $x_e,T_e,w(x_e)$ with
$z,Y$ replaced by $z_*,Y_*$.

\subsection{Sharpness of the recovery margins}
Two examples show how a projection discarded at $b$ can affect
the first return at an earlier point. Use $[a,b]=[-1,1]$, $c=0$,
$\eps T'=1$, the exact $M_j=\|\wed{q_j}U(0,-1)\|$ and
$P=I$, $K=0$ on $[0,1]$.

\begin{example}\label{ex:shear}
For $u,r_0>0$ let
\begin{equation}\label{eq:shear}
 U_x=e^{(x-u)/\eps}
 \begin{pmatrix} e^{(x-r_0)/\eps}&0\\1&1\end{pmatrix}
 \qquad(0\le x\le1).
\end{equation}
Thus $A=\diag(2,1)$, $G_1(x)=x$ and $\chi_1(x)=e^{-x/\eps}$.
The prediction $Y$ drops the lower left entry.

To realize \eqref{eq:shear} smoothly take
$A=f I+h E_{11}+\eps\psi E_{21}$ on $[-1,0]$, where $E_{ij}$
are matrix units. Choose smooth $f,h$ with integrals $-u,-r_0$,
respectively, both equal to one near zero and each first
nonpositive and then nonnegative. Take $f$ strictly negative
and $h$ zero through $-1/2$. Use a smooth nonnegative $\psi$
of integral one supported inside $(-3/4,-1/2)$. Thus the shear
is complete before $h$ acts. The primitive of $f$ from $-1$
is bounded above by a negative constant from the start of the
shear, and that of $h$ is nonpositive. This excludes earlier
returns. The construction is uniform for $u,r_0$ in compact
subsets of $(0,\infty)$.

For $0<p<u<r_0<1$ we have $\gamma_1=r_0+O(\eps)$.
For input $e_1$ the predicted hit is at $(u+r_0)/2$ whereas the
true norm $e^{(x-u)/\eps}(1+e^{2(x-r_0)/\eps})^{1/2}$ first
reaches one at $u+o(1)$. The difference $r_0-p$ can be arbitrarily
small. Even with $p=u=r_0$, the relative vector error at $p$,
measured against the true image, is $1/\sqrt2$.

For $0<p<u<1<r_0<2-u$ the second row dominates at both $0$
and $1$. Now $Q(b)\to1$ but
$\widehat\gamma_1=r_0+O(\eps)$ and
$\eps\log\widehat Q(p)=r_0-p+O(\eps)$. At $p$,
\[
 \eps\log\frac{\|U_pv\|}{\|Y(p)v\|}
 =\begin{cases}
 \phantom{-}(\eps/2)\log(1+e^{2(r_0-p)/\eps}),&v=e_1,\\
 -(\eps/2)\log(1+e^{2(r_0-p)/\eps}),&v=e_1-e_2.
 \end{cases}
\]
The two limits are $\pm(r_0-p)$. Thus the coefficient of
$\eps\log(1+C\widehat Q)$ in \eqref{eq:log} is sharp for both signs.

Finally take $0<p<1$, $h_0=\eps^\mu$, $\mu>0$, and
\[
 r_0=p+\eps\log h_0,\qquad
 u=p+\frac{\eps}{2}\log\frac{2}{1+h_0^2},\qquad
 v=\frac{(-h_0,1)^T}{\sqrt{1+h_0^2}}.
\]
Then $\gamma_1=r_0+O(\eps)$, $Q(p)\asymp h_0$, and
$\|U_pY(p)^{-1}-I\|=h_0$. The predicted hit is at $p$.
The true first hit is at $p+\eps t$, where
\[
 e^{4t}+(1-h_0)^2e^{2t}=2,\qquad t=h_0/3+O(h_0^2).
\]
The left side is strictly increasing with derivative six at
$t=h_0=0$. Thus a coefficient $\mu<1$ of $\eps\log(1/\eps)$
in \eqref{eq:margin} does not suffice for \eqref{eq:return}
uniformly up to the left endpoint of recovery.
\end{example}
For a larger group the first mechanism in
Theorem~\ref{thm:examples} changes the required order of the
margin. In the next example the integrated gap exceeds the loss
by a positive multiple of $\Delta$, yet the error in position
also has order $\Delta$.

\begin{example}\label{ex:pulse}
Fix $0<p<1$ and $r\ge2$. Take the smooth nonnegative
one-periodic pulse $u$ from Case~1 in the proof of
Theorem~\ref{thm:examples}, with $m=r$ and $s=1$. It has unit
integral per period and support inside each period short
enough for \eqref{eq:pulse}. On $[0,1]$ write
\[
 \Delta=\eps^{1/(r+1)},\qquad
 D_0(x)=J+\Delta^r u(x\Delta/\eps)e_r e_1^T,\qquad
 \eps F'=D_0 F,\quad F(0)=I_r .
\]
The derivative of $D_0$ is uniformly bounded since
$\Delta^{r+1}=\eps$.
By the period calculation in Case~1 of that proof,
\begin{equation}\label{eq:pulse-growth}
 \eps\log\|F(x)e_1\|=\gamma\Delta x+O(\eps),\qquad
 \int_0^x\alpha_1(D_0(t))\dd t=\bar a\Delta x+O(\eps),
 \qquad\gamma>\bar a .
\end{equation}
Put $r_0=p-(\gamma+\bar a)\Delta p/2$ and
$u_0=3p+\gamma\Delta p+C_1\eps$ for a large fixed $C_1$.
Take
\[
 A=3I+\diag(1,D_0(x)),\qquad
 U_x=e^{(3x-u_0)/\eps}
 \begin{pmatrix}e^{(x-r_0)/\eps}&0\\ F(x)e_1&F(x)\end{pmatrix}.
\]
Use the first coordinate in dimension $r+1$ as input.

As in Example~\ref{ex:shear}, use scalar and first-coordinate
coefficients of integrals $-u_0,-r_0$ on $[-1,0]$, now equal
to three and one near zero. After the shear from coordinate
one to two, add $l(x)J$ on the last $r$ coordinates, with $l$
smooth of integral zero, supported after the shear and equal to
one near zero. The extra exponential equals the identity at zero
and grows at most polynomially in $1/\eps$ earlier by nilpotence.
The scalar contraction before the shear dominates this growth.
The joins are smooth because $u$ vanishes near the integers.

The real gap is at least $1/2$ for small $\eps$. At $b$ the
first row dominates since $1-r_0\to1-p>0$ and
$\eps\log\|F(1)\|=O(\Delta)$ by Theorem~\ref{thm:main} and
\eqref{eq:pulse-growth}. Hence $\gamma_1=r_0+O(\eps)$,
$Q(b)$ is exponentially small and
\[
 G_1(p)-\gamma_1=(\gamma-\bar a)\Delta p/2+O(\eps)>0 .
\]
Projection at $b$ discards the entire lower left column.
The predicted position is
\[
 (u_0+r_0)/4=p+(\gamma-\bar a)\Delta p/8+O(\eps).
\]
At $p$ the actual norm lies between a fixed positive constant
and $1/2$ by \eqref{eq:pulse-growth} and the choice of $C_1$.
Since $\sym A\ge I$ on $[0,1]$, the true first hit is at
$p+O(\eps)$. Thus the error has order $\Delta$ in position
and $\Delta/\eps$ in time. The logarithmic error in
\eqref{eq:log} at $p$ has order $\Delta$ as well.
\end{example}

\section{Attained volumes and simultaneous cancellations}
\label{sec:mergers}

The equalities $\eps\log\|\wed j U_b\|=S_j(b,a)+o(1)$ for
all $1\le j\le n$ are compatible with severe losses for
individual vectors. We show this at coalescing spectral
crossings in a family which generates the full matrix algebra
on every open interval. The reason is that volume growth tests
minors of a connection matrix, while the return of a single
vector tests its distance from a succession of kernels.

\subsection{Two tests on a connection matrix}
Suppose a transfer has the factorization
\begin{equation}\label{eq:weighted}
 \mathcal U=T_+ V_+\mathcal C V_- T_-,
 \qquad V_{\pm}=\diag_i(e^{a_{\pm,i}/\eps}H_{\pm,i}).
\end{equation}
The two block partitions may differ. On each side the real weights
are nonincreasing with cumulative block sizes $q_{\pm,i}$.
Assume $T_\pm,\mathcal C$ and their inverses are uniformly
bounded. For both signs suppose
$\max\{\|H_{\pm,i}\|,\|H_{\pm,i}^{-1}\|\}\le e^{\tau/\eps}$
with $\tau\ge\eps$.
For an index set $I$, let $a_\pm(I)$ denote the sum of its
weights, each block weight repeated according to block size.
Let $\mathcal C^{(i)}$ be the first $q_{+,i}$ rows. For a unit
vector $v$ put
\begin{equation}\label{eq:losses}
 z=V_-T_-v,\qquad \widehat z=z/\|z\|,\qquad
 L_i=-\eps\log\dist(\widehat z,\ker\mathcal C^{(i)}).
\end{equation}
These losses decrease weakly from a possibly infinite value to
zero. Every full rank hypothesis below includes a uniform positive
lower bound on the least nonzero singular value.

\begin{proposition}\label{prop:connection}
Uniformly in $v$ and $1\le j\le n$,
\begin{align}
 \eps\log\|\mathcal U v\|
 &=\eps\log\|z\|+\max_i(a_{+,i}-L_i)+O(\tau),\label{eq:prefix}\\
 \eps\log\|\wed j\mathcal U\|
 &=\max_{|I|=|J|=j}\{a_+(I)+a_-(J)
         +\eps\log|\det\mathcal C[I,J]|\}+O(\tau).\label{eq:minors}
\end{align}
If every rectangle of the first $q_{+,i}$ rows and first
$q_{-,k}$ columns has full rank, the maximum in \eqref{eq:minors}
equals the sum of the largest $j$ weights on each side up to
$O(\eps)$, even for cuts within blocks.

Let $E$ be the first incoming coordinate block of dimension
$r_-$, and $i_*$ the first index with $q_{+,i_*}\ge r_-$.
Suppose $\mathcal C^{(i)}|_E$ has full rank for $i\le i_*$.
If $\tau=o(1)$, the first incoming weight exceeds the remaining
ones by a fixed gap, and $\|\operatorname{proj}_E T_-v\|\ge c>0$,
then $\eps\log\|z\|=a_{-,1}+O(\tau)$,
$L_{i_*}=O(\eps)$ and restricting the maximum in
\eqref{eq:prefix} to $i\le i_*$ changes it by at most $O(\eps)$. Conversely, all lists
$+\infty\ge l_1\ge\cdots\ge l_{i_*}=0$ are attainable by
unit inputs with $T_-v\in E$, to $L_i=l_i+O(\eps)$ for finite
entries and exactly for infinite entries.
\end{proposition}

\begin{proof}
For \eqref{eq:prefix}, write $u=\mathcal C\widehat z$ in outgoing
blocks. Since the weights decrease,
\[
 \max_i e^{a_{+,i}/\eps}\|u_i\|
 \asymp\max_i e^{a_{+,i}/\eps}\|\mathcal C^{(i)}\widehat z\|.
\]
Each row restriction of $\mathcal C$ has least singular value
at least $\|\mathcal C^{-1}\|^{-1}$ by testing its adjoint.
Its value on $\widehat z$ thus has norm comparable to the distance
in \eqref{eq:losses}. The outer factors and the $H_{+,i}$
cost $O(\tau)$ in the scaled logarithm.

For \eqref{eq:minors} commute the $H_{\pm,i}$ past the scalar
weights on their own sides to the outside. Their removal costs
$O(\tau)$ by the two-sided norm bounds. The remaining exterior
matrix has entries equal to the weighted minors, and its norm
is comparable to the largest absolute entry. To see the effect
of full ranks, bracket $j$ on the two sides by successive
cumulative sizes $u\le j\le U$ and $w\le j\le W$, allowing
zero. We need a nonsingular $j$-minor in the $U$ by $W$ rectangle
containing the first $u$ rows and $w$ columns. Suppose $u\le w$,
transposing if necessary. On the first $w$ columns the first
$u$ rows extend to $w$ independent rows among the first $U$.
With this pivot, the remaining Schur complement has rank at least
$j-w$, so the minor extends to size $j$. For $w=0$ use the rank
of the entire rectangle. This minor has the largest weight.
Compactness and the rank margins bound the largest absolute
determinant among such choices away from zero.

Finally, the incoming gap gives the estimate for $\|z\|$ and
$\dist(\widehat z,E)=O(e^{-c/\eps})$. Injectivity on $E$ at
$i_*$ gives $L_{i_*}=O(\eps)$, so later terms cannot improve
the maximum by more than $O(\eps)$. For the converse put
$F_0=E$ and $F_i=E\cap\ker\mathcal C^{(i)}$. The ranks give
strict inclusions down to $F_{i_*}=0$. Choose unit vectors
$w_i\in F_{i-1}\cap F_i^\perp$ and set
\[
 z_0=\sum_{i=1}^{i_*}e^{-l_i/\eps}w_i,\qquad
 v=\frac{T_-^{-1}V_-^{-1}z_0}{\|T_-^{-1}V_-^{-1}z_0\|}.
\]
The $w_i$ are orthogonal, $1\le\|z_0\|\le\sqrt{r_-}$ and
$\dist(z_0,F_i)^2=\sum_{k\le i}e^{-2l_k/\eps}$. This distance
is comparable to $\|\mathcal C^{(i)}z_0\|$ by the restricted
rank margins. Since $\widehat z=z_0/\|z_0\|$, the claims follow.
\end{proof}
\subsection{A coupled passage with merging eigenvalues}
We now realize \eqref{eq:weighted} with arbitrary prescribed
group sizes $n_1,\ldots,n_\ell$, $\ell\ge2$. Take a compact
family of real matrices
$D=\diag(D_1,\ldots,D_\ell)$ with $\sym D\ge gI$, $g>0$.
All eigenvalues of $D_i$ have real part $\gamma_i$ with
$\gamma_1>\cdots>\gamma_\ell>0$ and uniform strict gaps.
With finitely many real parameters $\xi_l$ in a compact set put
\begin{equation}\label{eq:family}
 \begin{aligned}
 f_\xi(t)&=e^{-t^4}\prod_l(t-\xi_l)^2,\qquad h=\sqrt\eps,\\
 A(x)&=xD+\frac h\sigma f_\xi\left(\frac{x}{\sigma h}\right)B,
                \qquad -1\le x\le b,\quad b>1 .
 \end{aligned}
\end{equation}
Here $B$ ranges in a compact set of real matrices and $\sigma>0$
is small and fixed. The coefficients are analytic in $x$, with
a uniform Lipschitz bound for fixed $\sigma$. Write $\lambda=1/\eps$.
In the variable $t=x/(\sigma h)$, removing the free evolution
$e^{\sigma^2t^2 D/2}$ gives the equation
\begin{equation}\label{eq:central}
 Z'=f_\xi(t)e^{-\sigma^2t^2 D/2} B e^{\sigma^2t^2 D/2}Z,\qquad
 \mathcal C=Z(+\infty,-\infty),
\end{equation}
where $Z(t,v)$ denotes the propagator from $v$ to $t$.
Since $x<0$ on entry, the fastest incoming group is the
\emph{last} in physical column order. For the rank test in
Proposition~\ref{prop:connection} we take the column groups of
$\mathcal C$ in order $(\ell,\ldots,1)$ and the row groups in
order $(1,\ldots,\ell)$.

\begin{theorem}\label{thm:family}
The limit in \eqref{eq:central} exists, with
$\|\mathcal C\|+\|\mathcal C^{-1}\|\le C$. On every $[x_0,b]$ with $x_0>0$,
\begin{equation}\label{eq:dense}
 U(x,-1)=\mathcal U(x)+O(e^{-c\lambda^2}),\qquad
 \mathcal U(x)=e^{\lambda x^2D/2}\mathcal C e^{-\lambda D/2}.
\end{equation}
The error estimate holds through two derivatives in $x$ or
$\lambda$ at fixed $D,B,\xi,\sigma$. For each exterior power,
the error and these derivatives applied to $v$ are bounded by
$C e^{-c\lambda^2}\|(\wed j U(x,-1))v\|$, with $c$ possibly
decreased.

Let $J$ be tridiagonal with positive sub- and superdiagonals.
For $B$ sufficiently close to $J$ and $\sigma$ sufficiently
small, every minor of $\mathcal C$ taken in increasing
physical row and column order has a uniform positive lower
bound. For fixed $D$, in this
neighbourhood in $\R^{n\times n}$
there is an open dense set of $B$ for which the values of $A$
on every open interval generate the full complex matrix algebra.
These assertions require no separation among the $\xi_l$.
\end{theorem}

\begin{proof}
The coefficient in \eqref{eq:central} and its first derivative
are bounded by $C e^{-t^4/2}$ for bounded $\sigma$. Integrating
the ordered series gives convergence, the inverse bound and
continuity including $\sigma=0$. The tails beyond
$-\sqrt\lambda/\sigma$ and $x\sqrt\lambda/\sigma$ cost
$O(e^{-c\lambda^2})$. Differentiating at the two moving endpoints
uses the coefficient and its first derivative there, with
only polynomial factors in $\lambda$. The outer exponentials
in \eqref{eq:dense}, their inverses and their derivatives through
order two are bounded by $e^{C\lambda}$. Hence the absolute
estimate holds also for wedges by multilinearity. The inverse
bound $\|(\wed j U)^{-1}\|\le e^{C\lambda}$ gives the relative
estimate with the undifferentiated image on the right.

At $\sigma=0$ we have $\mathcal C=e^{uB}$ with
$u=\int_\R f_\xi$, which has a positive minimum on the compact parameter set.
For $B=J$ all minors are positive by Schwarz's theorem
\cite[Theorem~6]{MS}. In fact, the minors of order $j$ are the entries of
$\wed j(e^{uJ})=e^{uJ^{[j]}}$. Each off-diagonal move in $J^{[j]}$
shifts one index to a vacant neighbour and has positive sign
since the order is preserved. Every $j$-subset can reach
$\{1,\ldots,j\}$ by left shifts, each reversible. For large $c$
the matrix $H=J^{[j]}+cI$ is nonnegative. Hence every entry of
$e^{uH}$ has a positive term in its series and $e^{uJ^{[j]}}=e^{-cu}e^{uH}$
is positive entrywise. Continuity gives the neighbourhood and
uniform lower bounds.

The scalar coefficients of $D$ and $B$ in \eqref{eq:family}
are independent on every open interval by analyticity and
decay at infinity. For nonscalar $D$ there is a real basis in
which all off-diagonal entries are nonzero. Each entry of
$S^{-1}DS$ times $\det S$ is polynomial in $S$, and for each
off-diagonal position it is nonzero in some basis by choosing
$v,Dv$ independent. The product of these polynomials with
$\det S$ therefore has a nonzero value. Choose a $B$ diagonal
with distinct entries in that basis. Polynomial interpolation
gives all diagonal matrix units, and multiplying $D$ on both
sides by these gives the remaining units up to nonzero factors.
Some determinant of $n^2$ vectorized words in $D,B$ is thus a
nonzero polynomial in $B$. Its nonvanishing is open and dense,
and full generation is open by the same determinant test.
\end{proof}

Take $B$ with simple spectrum, possible also under full generation.
At $x=\sigma h\xi_l$ the coefficient equals $xD$, with a
multiple eigenvalue whenever $D$ has one. At a prescribed zero
$\xi_l=0$ all eigenvalues meet and $A'(0)=D$. Thus the order
of the groups in real part reverses across zero. The
degeneracies are isolated for fixed $\eps$, since the
discriminant of $B+zD$ is nonzero at $z=0$ and the ratio of
the two scalar coefficients is nonconstant. If $D$ has a
multiple root, distinct collisions can therefore merge as
several $\xi_l$ tend to zero.

The signs of the minors depend on the coupling. In fact, if
$B$ in \eqref{eq:central} may depend analytically on $t$ with
the resulting coefficient integrable on $\R$, every real
$\mathcal C$ of positive determinant occurs.
By polar decomposition and planar rotations write
$\mathcal C=e^K e^S$ with $K$ skew-symmetric and $S$ symmetric.
Put $I_f=\int_\R f_\xi$, $F(t)=I_f^{-1}\int_{-\infty}^t f_\xi$
and take
\[
 B(t)=I_f^{-1} e^{\sigma^2t^2D/2}
 (K+e^{K F(t)} S e^{-K F(t)})e^{-\sigma^2t^2D/2}.
\]
Then $Z(t,-\infty)=e^{K F(t)}e^{S F(t)}$ by differentiation,
and $f_\xi B$ and its derivative decay as $O(e^{-t^4/2})$.
Conversely the determinant is positive by integrability and
the trace formula.
\subsection{All leading volumes and an interval of first returns}
Use constant $B$ and $\sigma$ as in the positive-minor assertion
of Theorem~\ref{thm:family}. Write $\beta_1,\ldots,\beta_n$
for $\gamma_1,\ldots,\gamma_\ell$ repeated according to group size
in decreasing order. Put $\tau=\eps\log(1/\eps)$, improved to
$\tau=\eps$ when all $D_i-\gamma_i I$ are skew-symmetric.
The last physical block $E$ is therefore the first incoming
block in \eqref{eq:weighted}. Let $r_-=n_\ell$ and put
\[
 q_i=\sum_{k\le i}n_k,\quad q_0=0,\quad i_*=\min\{i:q_i\ge r_-\},
 \qquad b_i=\sqrt{\gamma_\ell/\gamma_i},\qquad
 A_i(x)=(\gamma_i x^2-\gamma_\ell)/2 .
\]
Use \eqref{eq:losses} with $z=e^{-\lambda D/2}v$ and the first
$q_i$ rows of $\mathcal C$ in physical order. Take $\eps T'=1$.

\begin{corollary}
For every fixed $x_0>0$\label{cor:family} and $x_0\le x\le b$,
\begin{equation}\label{eq:attained}
 \eps\log\|\wed j U(x,-1)\|
 = S_j(x,-1)+O(\tau)
 =\frac12\sum_{l=1}^j(\beta_l x^2-\beta_{n+1-l})+O(\tau).
\end{equation}
For a unit input $v$ with $\|\operatorname{proj}_E v\|\ge c>0$,
the first return is
\begin{equation}\label{eq:envelope}
 x_e=\min_{i\le i_*}\sqrt{\frac{\gamma_\ell+2L_i}{\gamma_i}}
                 +O(\tau).
\end{equation}
All limiting loss lists through $i_*$ in
Proposition~\ref{prop:connection} occur with $v\in E$. For fixed $D$, limiting first
returns with such varying inputs fill $[b_1,b_{i_*}]$. For
sufficiently small fixed $x_0>0$, using the unit level of
$\|\mathcal U(x)v\|$ on $[x_0,b]$ gives errors $O(e^{-c\lambda^2})$
in position, time and direction.
\end{corollary}

\begin{proof}
Schur triangularization of $D_i$ bounds the norm of
$e^{u(D_i-\gamma_i I)}$ for either sign of $u$ by
$C(1+|u|)^{n_i-1}$, by integration of the triangular terms.
In the skew-symmetric case the norm is one. In \eqref{eq:dense}
the outgoing weights are $\gamma_i x^2/2$ and the incoming
weights $-\gamma_i/2$, the latter taken in reverse group order
in \eqref{eq:weighted}. Permuting the incoming coordinates only
changes signs and positions of minors. Thus \eqref{eq:minors}
gives the right side of \eqref{eq:attained}, using a constant
multiple of $\tau$ for the block distortions.

To compare with $S_j$, scale $x=\sigma h t$ in \eqref{eq:family}.
After division by $h(1+|t|)$ the matrices $A(x)$ and $xD$ are
bounded and differ by $O(f_\xi(t)/(1+|t|))$. Lemma~\ref{lem:roots}
with $m=n$ pairs their unscaled eigenvalues within
\[
 C h(1+|t|)^{1-1/n} f_\xi(t)^{1/n}.
\]
For a difference bounded away from zero in the scaled matrices
one simply increases $C$. The sum of the $j$ largest real parts
therefore changes in integral by $O(h^2)=O(\eps)$, since the
displayed weight in $t$ is integrable uniformly. For $xD$,
integration on the two sides of zero gives the indicated sum.
This proves \eqref{eq:attained}.

On any fixed $[c,b]$ with $0<c<b$ the groups have gaps in
real part bounded below by some $g_0>0$ for small $\eps$.
For $q=q_j$ take $M_j=\exp((S_q(c,-1)+Cd)/\eps)$ from
Theorem~\ref{thm:main}. By \eqref{eq:attained} at $b$, the
loss denoted by $\gamma_j$ in \eqref{eq:costs} is
$Cd+O(\tau)=o(1)$. For fixed $c<p<b$,
$G_j(p)\ge g_0(p-c)>0$ at every cut. Hence the fixed margin
after Corollary~\ref{cor:margins} holds and $Q(p)$ is
exponentially small.

We check the first hit separately. The term containing $B$ in
\eqref{eq:family} has integrated norm $O(\eps)$. The radial rate
is strictly negative on $[-1,-x_0]$ and uniformly positive on
$[x_0,b]$ for small $\eps$. On $[-x_0,x_0]$ the scaled logarithm
is bounded above by
\[
 -g(1-x_0^2)/2+\|D\|x_0^2/2+O(\eps)<0
\]
for small fixed $x_0$. By \eqref{eq:prefix} and the ranks on $E$,
we have
\[
 \eps\log\|U(x,-1)v\|=\max_{i\le i_*}(A_i(x)-L_i)+O(\tau)
 \qquad(x_0\le x\le b).
\]
Here $L_{i_*}=O(\eps)$. This maximum increases with slope at
least $\gamma_\ell x_0$ and is positive at $b$ for small $\eps$.
Its zero gives \eqref{eq:envelope}.
The two extreme roots bound all limits. For any
$x\in[b_1,b_{i_*}]$ take $l_i=A_1(x)$ for $i<i_*$ and
$l_{i_*}=0$ in Proposition~\ref{prop:connection}. This gives
the claimed limit. Finally, $\mathcal U(x)$ evolves by $xD$
and satisfies the same outward inequality on $[x_0,b]$.
Apply Proposition~\ref{prop:hit} and \eqref{eq:dense}, absorbing
polynomial factors in the exponential error.
\end{proof}
\subsection{Cancellation with a fixed input}
Suppose $i_*\ge2$ and $D_i=\gamma_i I+\Omega_i$ with
$\Omega_i$ skew-symmetric. On $E$ take $\Omega_\ell=\omega J_0$,
$\omega>0$, where $J_0$ generates unit rotation on the first
two coordinates and vanishes on the rest. Hold $D,B,\xi,\sigma$
fixed. Denote the submatrix in row group $i$ and column group
$\ell$ of $\mathcal C$ by $C_i$.

Put $q=q_{i_*-1}$. Restrict the first $q$ rows on $E$ to its
first $q+1$ coordinates. Form the vector of alternating maximal
minors by deleting each column in turn, normalize it to length
one and extend it by zeros in $E$. Call this vector $w$.
Expansion by the last row shows that $C_iw=0$ for $i<i_*$
and $C_{i_*}w\ne0$. The first two entries of $w$ have opposite
signs, so every component of $C_iJ_0w$ is nonzero.
Define
\[
 d_i=\tfrac{\omega}{2}\|C_i J_0 w\|\quad(i<i_*),\qquad
 d_{i_*}=\|C_{i_*}w\|,\qquad \lambda_k=4\pi k/\omega .
\]
At $\lambda_k$ the incoming rotation is the identity. Thus the
coordinate blocks $i<i_*$ of $\mathcal U(x)w$ vanish exactly, whereas
\eqref{eq:dense} bounds the corresponding blocks of $U(x,-1)w$
by $O(e^{-c\lambda_k^2})$ on $[x_0,b]$. For fixed
$x\in(b_1,b_{i_*})$ we ask how far $\lambda$ can vary from
$\lambda_k$ while the return still occurs after $x$.

\begin{theorem}\label{thm:fixed}
For $v=w$ the limiting first returns as $\lambda\to\infty$ fill
$[b_1,b_{i_*}]$. Given $x\in(b_1,b_{i_*})$, the component of
$\{\lambda:x_e>x\}$ containing $\lambda_k$ has endpoints, for large $k$,
\begin{equation}\label{eq:width}
 \lambda_k\ \pm\ d_1^{-1}e^{-\lambda_k A_1(x)}(1+o(1)).
\end{equation}
For $\lambda=\lambda_k+\alpha e^{-\lambda_k A_1(b_{i_*})}$
with bounded real $\alpha$, the physical time satisfies
\begin{equation}\label{eq:mixture}
 \begin{aligned}
 T_e-\lambda(1+b_{i_*})&=t+o(1),\\
 \alpha^2 d_1^2 e^{2\gamma_1 b_{i_*}t}
       +d_{i_*}^2 e^{2\gamma_{i_*} b_{i_*} t}&=1 .
 \end{aligned}
\end{equation}
\end{theorem}
\begin{proof}
For every unit $v\in E$, orthogonality in the outgoing blocks
gives on $[x_0,b]$
\begin{equation}\label{eq:rotation}
 \|U(x,-1)v\|^2=
 \sum_{i=1}^\ell e^{2\lambda A_i(x)}
       \|C_i e^{-\lambda\Omega_\ell/2}v\|^2+O(e^{-c\lambda^2}).
\end{equation}
For $v=w$ and $\eta=\lambda-\lambda_k$ small, the amplitudes
inside the sum are $d_i|\eta|+O(\eta^2)$ for $i<i_*$ and
$d_{i_*}+O(|\eta|)$ at $i_*$. At $\lambda_k$ the limiting return
is therefore $b_{i_*}$, while at a fixed sufficiently small
nonzero $\eta$ it is $b_1$. Continuity of the transverse hit and
Corollary~\ref{cor:family} give the interval of limits.

At $\lambda=\lambda_k+\alpha e^{-\lambda_k A_1(x)}$ with fixed
interior $x$, the squared norm tends to $\alpha^2 d_1^2$ in
$C^1$ on compact $\alpha$-intervals. Indeed the terms with
$1<i<i_*$ have $A_i(x)<A_1(x)$ and $A_{i_*}(x)<0$.
The derivative follows by Taylor expansion of the rotation
before taking squared norms and by the derivative estimate in
Theorem~\ref{thm:family}. A strict delay past $x$ is equivalent
to squared norm below one there. The two transverse level crossings
give \eqref{eq:width}. On the scale of \eqref{eq:mixture} put
$x=b_{i_*}+t/\lambda$. The limiting squared norm is the sum in
\eqref{eq:mixture}, strictly increasing from zero to infinity.
Its roots at level one stay bounded for bounded $\alpha$.
The outward inequality gives the time estimate.
\end{proof}

At the endpoint $x=b_{i_*}$ we have $A_{i_*}(x)=0$.
Thus the term from group $i_*$ in \eqref{eq:mixture} persists
even at $\alpha=0$, unlike the corresponding term at the
interior sections in \eqref{eq:width}.

To make all $i_*$ groups contribute to the same time correction,
we now vary the incoming vector with $\lambda$.
For $i<i_*$ choose unit $w_i\in E$ in
the kernel of the first $q_{i-1}$ rows with $C_i w_i\ne0$,
and take $w_{i_*}=w$. For real $a_i$ with $a_{i_*}=1$, put
\[
 z_0=\sum_{i=1}^{i_*} a_i e^{-\lambda A_i(b_{i_*})}w_i,
 \qquad v=e^{\lambda\Omega_\ell/2} z_0/\|z_0\|.
\]
Then $\|z_0\|\to1$. In row group $i\le i_*$, terms with $j>i$
vanish after multiplication by $C_i$, and terms with $j<i$
are exponentially smaller at $x=b_{i_*}+t/\lambda$.
For $i>i_*$ we have $A_i(b_{i_*})<0$. Thus
$T_e-\lambda(1+b_{i_*})=t+o(1)$, where \eqref{eq:rotation} gives
\begin{equation}\label{eq:many}
 \sum_{i=1}^{i_*}a_i^2\|C_i w_i\|^2 e^{2\gamma_i b_{i_*}t}=1 .
\end{equation}
\subsection{Concrete crossings and four competing groups}
The following choices give explicit coupling matrices.
Take $B$ with ones on the sub- and superdiagonals and zeros
elsewhere, $\omega=1$, and all rotations outside $E$ zero.
For $n_1=1$ the projection $e_1e_1^T$ is a polynomial in $D$.
The columns $B^k e_1$, $0\le k<n$, form a basis, since the
last nonzero coordinate of $B^k e_1$ is at $k+1$ and equals
one. Thus $B^k e_1e_1^T B^l$ span all matrices. Also $B$ is
symmetric with simple spectrum by the same cyclicity.
For $(n_i)=(1,2)$ and $(\gamma_i)=(2,1)$ the interval in
Theorem~\ref{thm:fixed} is $[1/\sqrt2,1]$. For $(n_i)=(1,1,2)$
and $(\gamma_i)=(3,2,1)$ it is $[1/\sqrt3,1/\sqrt2]$.
Both have a simultaneous crossing for $\xi_1=0$.

Now take $(n_i)=(1,2,1,5)$ and $(\gamma_i)=(4,3,2,1)$.
Here $i_*=4$. With $\xi_1=0$ the multiple eigenvalues at
$\sigma h\xi_2$ merge into the crossing at zero as $\xi_2\to0$.
For fixed $D,B,\xi,\sigma$, use Proposition~\ref{prop:connection}
to choose varying inputs in $E$ with prescribed limiting losses
$L(1,1/2,1/6,0)$, $L\ge0$. For these prepared inputs,
\eqref{eq:envelope} gives the solid curve of Figure~\ref{fig:four}
for the limiting squared exit,
\begin{equation}\label{eq:four}
 \min\{1/4+L/2,\ 1/3+L/3,\ 1/2+L/6,\ 1\}.
\end{equation}
All four branches occur. For the fixed input $w$ take
$\lambda=\lambda_k+\eta_0 e^{-\lambda_k L}$ with $\eta_0>0$
small and fixed. The expansion in the proof of
Theorem~\ref{thm:fixed} gives limiting losses $L(1,1,1,0)$.
By \eqref{eq:envelope} the dashed curve is
$\min\{1/4+L/2,1\}$, with a single change at $L=3/2$.

In this example \eqref{eq:attained} follows from the positive
minors as in Corollary~\ref{cor:family}. For individual inputs,
any one of four groups can determine the leading return
position in \eqref{eq:four}. The weights in \eqref{eq:many}
allow all four to enter the same correction to physical time.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=3.24cm,y=5.4cm,>=Latex,font=\small]
\foreach \x/\y in {.5/.5,1/{2/3},1.5/1,3/1}
  \draw[black!35,densely dotted] (\x,.2)--(\x,\y)--(0,\y);
\draw[->] (0,.2)--(3.76,.2) node[right] {$L$};
\draw[->] (0,.2)--(0,1.13);
\node[rotate=90] at (-.40,.67) {limiting $x_e^2$};
\foreach \x/\lab in {0/0,.5/{1/2},1/1,1.5/{3/2},2/2,3/3}
  \draw (\x,.2)--++(0,-.019) node[below] {$\lab$};
\foreach \y/\lab in {.25/{1/4},.5/{1/2},{2/3}/{2/3},1/1}
  \draw (0,\y)--++(-.035,0) node[left] {$\lab$};
\draw[deepblue,line width=1.65pt] (0,.25)--(.5,.5)--(1,{2/3})--(3,1)--(3.55,1);
\draw[burnt,line width=1.1pt,dash pattern=on 5pt off 3pt]
  (0,.25)--(1.5,1)--(3.55,1);
\foreach \x/\y in {.5/.5,1/{2/3},3/1}
  \filldraw[fill=white,draw=deepblue,line width=1.15pt] (\x,\y) circle[radius=2.4pt];
\fill[burnt] (1.5,1) ++(-2.6pt,-2.6pt) rectangle ++(5.2pt,5.2pt);
\node[burnt] (fixed) at (.56,.91) {fixed input};
\draw[burnt,dashed,->] (fixed.south) -- (.98,.75);
\node[deepblue] (prepared) at (2.49,.53) {prepared inputs};
\draw[deepblue,->] (prepared.north) -- (2.03,.817);
\end{tikzpicture}
\caption{Squared exit limits for prepared inputs \eqref{eq:four} and the fixed input $w$ (dashed).}
\label{fig:four}
\end{figure}

\appendix
\section{A metric of bounded variation along a polynomial path}
\label{app:metric}

For Theorem~\ref{thm:semigroup} we first find a uniformly
equivalent metric at each matrix, then control its variation
using the polynomial approximant. Lemma~\ref{lem:metric} is
the implication (1) $\Rightarrow$ (4) of the continuous-time
Kreiss matrix theorem \cite[Theorem~2.2]{Jin} applied to the
family with fixed $n,K$, after rescaling each metric to have
least eigenvalue one.

\begin{lemma}\label{lem:metric}
If $B$ is an $n\times n$ complex matrix and $\|e^{tB}\|\le K$
for all $t\ge0$, there is a Hermitian $I\le P\le H I$ with
$B^*P+PB\le0$, where $H$ depends only on $n$ and $K$.
\end{lemma}
\begin{proof}
The scalar case is immediate. Assume the result in lower
dimensions. If it fails in dimension $n$, choose $B_l$ for
which no $P$ works with $H=l$. Subtract $\ii\Im(\tr B_l)I/n$
and normalize to norm one. This preserves the admissible metrics
and semigroup bound, and a scalar imaginary matrix admits $P=I$.
A subsequential limit $B$ has norm one and real trace, and
$\|e^{tB}\|\le K$ for every $t\ge0$.

If all eigenvalues have negative real part, the positive matrix
\[
 P=\int_0^\infty e^{tB^*} e^{tB}\dd t
 \quad\text{satisfies}\quad B^*P+PB=-I .
\]
The strict inequality persists nearby and a fixed rescaling
gives $P\ge I$. If the only distinct eigenvalue is on the
imaginary axis, boundedness excludes a nontrivial Jordan block.
The limit is then scalar, hence zero by the trace condition.
In every remaining case separate at least two spectral groups
by fixed contours. The spectral projections are uniformly
bounded near the limit. Concatenating orthonormal bases of the
ranges gives a basis with uniformly bounded inverse, since each
coordinate block is obtained by a bounded projection followed
by an isometry. On each range the semigroup bound is still $K$.
By induction the direct sum of the metrics, transported back and
rescaled, has a uniform bound. This contradicts the choice of
sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:semigroup}]
We construct a selection, estimate its variation by counting
level crossings, and apply the resulting metrics to products
of frozen exponentials.

\step{Step 1. Selection.}
At $Z=Q(x)$ consider the pairs $(Y,P)$ satisfying
\begin{equation}\label{eq:choose}
 \|Y-Z\|\le h,\qquad I\le P\le H I,\qquad
 Y^*P+PY\le2\alpha_1(Y)P .
\end{equation}
This set is compact and nonempty by Lemma~\ref{lem:metric}
applied to $A(x)-\alpha_1(A(x))I$. In the uniformly diagonalizable
case also require $[Y,P^{-1}Y^*P]=0$, namely normality in the
metric $P$. We may then use $H=K^2$ by declaring a diagonalizing
basis for $A(x)$ orthonormal and rescaling.

Select the lexicographic minimum in fixed real coordinates.
Feasibility and minimality are first-order conditions over
$\R$. Use real and imaginary parts, test matrix inequalities
on all vectors and express inverses by matrix identities. The spectral abscissa is the real part
of a root with none further to the right. Real quantifier
elimination \cite[Theorem~10]{Basu} expresses any such formula
as a finite Boolean combination of polynomial sign conditions in
its free variables. Thus for each real coordinate $p$ of $P$,
the test $p>t$ uses fixed polynomials in $Z,h,H,t$ independent
of the degrees $p_i$ of $Q$.

\step{Step 2. Variation.}
On piece $i$, substituting $Z=Q(x)$ with $h,H,t$ fixed gives
polynomials of degree at most $C p_i$. Identically zero tests
have constant sign. Thus the indicator of $p>t$ has variation
at most $C(1+p_i)$, including isolated values at roots and the
endpoints. For every partition of this piece,
\[
 \sum_l|p(x_l)-p(x_{l-1})|=
 \int_{-H}^H\sum_l|\mathbf1_{\{p(x_l)>t\}}-
                    \mathbf1_{\{p(x_{l-1})>t\}}|\dd t .
\]
Summing over coordinates and pieces, including jumps, gives
$\operatorname{Var}(P)\le C P_0$.

\step{Step 3. Products.}
At each $x$, $\|Y-A(x)\|\le2h$. Let $P_A$ be a metric from
Lemma~\ref{lem:metric} for $A(x)-\alpha_1(A(x))I$.
For $Yv=\lambda v$ with $\Re\lambda=\alpha_1(Y)$ we obtain
\[
 (\alpha_1(Y)-\alpha_1(A(x)))v^*P_Av
 \le \Re(v^*P_A(Y-A(x))v)\le 2Hh\|v\|^2.
\]
Thus $\alpha_1(Y)\le\alpha_1(A(x))+2Hh$. Under uniform diagonalizability,
the resolvent of $A(x)$
is bounded by $K/\dist(z,\spec A(x))$. The counting argument
of Lemma~\ref{lem:roots} pairs its roots with those of $Y$
within $Ch$. In the selected metric, $Z+\zeta(A-Z)$ differs
from $Y$ by $O(Rh)$. Thus \eqref{eq:choose} bounds the frozen
logarithmic rate for $j=1$ by $\alpha_1(A(x))+CRh$ in fast
time. With normality, the trace argument in \eqref{eq:volume}
gives $\sigma_j(A(x))+CRh$ for every $j$.

For two consecutive sample points we have
\[
 \widetilde P\le P+\|\widetilde P-P\|I
 \le e^{\|\widetilde P-P\|}P .
\]
Thus a change of metric costs at most
$\exp(j\|\widetilde P-P\|/2)$ in volume. For the product of
sampled exponentials the total cost is at most $\exp(CP_0)$ by
Step~2, with bounded end factors. The step generators
on successively finer partitions converge in $L^1$ on each
piece. For fixed $\eps,\zeta$ the propagators converge by
variation of constants, and the sums for $\sigma_j(A(x))$
converge by continuity. This proves \eqref{eq:semibound}.
\end{proof}

\section*{Declaration on the use of AI}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}